\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Long Möbius polynomials, short intervals and mollified moments},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\ov}{\overline}
\newcommand{\wh}{\widehat}
\newcommand{\E}{\mathbb E}
\newcommand{\T}{\mathbb T}
\newcommand{\n}{\mathfrak n}
\newcommand{\vph}{\varphi}
\newcommand{\mg}{\mathcal G}
\newcommand{\V}{\mathcal V}
\newcommand{\cU}{\mathcal U}
\newcommand{\cX}{\mathcal X}
\newcommand{\cP}{\mathcal P}
\newcommand{\e}{\mathrm e}

\newtheorem{cor}[thm]{Corollary}
\makeatletter
\renewcommand*\l@section{\vskip2.8pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother

\begin{document}
\begin{center}
{\LARGE\bfseries Long M\"obius polynomials, short intervals\\[4pt]and mollified moments\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $f$ denote the M\"obius or the Liouville function.
Assuming the Riemann hypothesis, we prove
\[
  \int_X^{2X}\bigg|\sum_{x<n\le x+h} f(n)\bigg|^2\dd x
           \ll_\eps Xh\sqrt{\log X}
     \qquad (1\le h\le X^{1-\eps}).
\]
Under the same hypothesis the mean square of the Riemann
zeta function on the critical line, mollified by the usual
linear M\"obius polynomial of length $T^\theta$, is bounded
for every fixed $\theta>0$. Smooth weights in $\log n/\log T$
give bounded moments of every fixed order.

The common estimate concerns products of shifted Dirichlet
polynomials of arbitrary fixed power length. We use a positive
test on the zeros to shorten the prime sums, while retaining
the Euler factors at small primes. Under the corresponding
hypotheses on zeros we also treat characters of a fixed
modulus and angular characters of the Gaussian integers.
For partial sums normalized by the square root of the length,
moments of order less than two tend to zero on averaging
logarithmically over lengths between any two fixed positive
powers of the family size.
\end{abstract}
\tableofcontents
\clearpage
\section{Two questions about long polynomials}\label{sec:problem}

Consider the sum of the M\"obius function on $(x,x+X^{3/4}]$,
where $X\le x\le 2X$. Its mean square leads, by Mellin inversion,
to a polynomial of length comparable to $X$ on a range of heights
of size $T=X^{1/4}$. Thus the polynomial has length $T^4$.
For general coefficients the mean value theorem loses a factor
of order $T^3$. For the M\"obius function we can reduce this
loss to $\sqrt{\log X}$, assuming the Riemann hypothesis (RH).

Write $\lambda(n)=(-1)^{\Omega(n)}$, where prime factors are
counted with multiplicity, and take $f=\mu$ or $\lambda$ throughout.

\begin{thm}\label{thm:variance}
Assume RH. For $0<\eps<1$, uniformly in $1\le h\le X^{1-\eps}$,
\begin{equation}\label{eq:var}
 \int_X^{2X}\bigg|\sum_{x<n\le x+h} f(n)\bigg|^2\dd x
                   \ll_\eps Xh\sqrt{\log X}.
\end{equation}
For $0<a<b$ fixed one also has
\begin{equation}\label{eq:intav}
  \int_{T^a}^{T^b}\frac1{x/T}
       \bigg|\sum_{x<n\le x+x/T}f(n)\bigg|^2\frac{\dd x}{x}
                          \ll_{a,b}\log T .
\end{equation}
\end{thm}

For instance, \eqref{eq:var} gives $o(h)$ cancellation off a set
of measure $o(X)$ if $h/\sqrt{\log X}\to\infty$ in this range.
The interest lies in the dependence on $h$ in the second moment.
Matom\"aki and Radziwi\l\l\ \cite{MR} obtain cancellation
unconditionally as soon as $h\to\infty$.
Under RH Chinis \cite[Theorem~1.2]{Ch} proves the variance bound
$Xh(\log X)^6$ for $\lambda$ in a shorter, subpolynomial range
of $h$. He also records a result of Gao with a large unspecified
logarithmic exponent, originally for $\mu$.
For asymptotic moments under uniform hypotheses on M\"obius
correlations see Ng \cite{Ng}. A bound for the variance at a given
length and cancellation on \emph{every} interval are distinct
questions. For the latter see, for example,
Matom\"aki, Pandey, Pliego, Ter\"av\"ainen and Wang \cite{MPPTW}.
In \eqref{eq:intav} the logarithm on the right is the order of
the mass of $\dd x/x$. The relative length is fixed throughout
the integration.

\subsect{Mollification}
At height $T$, try to cancel the zeta function with a polynomial
of length $T^2$. The coefficients at a prime $p$ have opposite
signs. To exploit this when taking a second moment, we need to
combine the two prime coefficients before estimating either
polynomial. This leads to another application of the same
estimate. Write $s=1/2+it$, $L=\log T$ and
\[
  M_{\theta,\beta}(s)=\sum_{n\le T^\theta}
        \frac{\mu(n)}{n^s}\bigg(1-\frac{\log n}{\theta L}\bigg)^\beta .
\]

\begin{thm}\label{thm:moll}
Assume RH. For fixed $\theta>0$ and $\beta>3/4$,
\begin{equation}\label{eq:moll}
       \frac1T\int_T^{2T}|\zeta(s) M_{\theta,\beta}(s)|^2\dd t
                             \ll_{\theta,\beta}1 .
\end{equation}
For $W\in C^\infty_c(\R)$ and any fixed $r>0$,
\begin{equation}\label{eq:smmol}
  \frac1T\int_T^{2T}\bigg|\zeta(s)\sum_n\frac{\mu(n)}{n^s}
              W\bigg(\frac{\log n}{L}\bigg)\bigg|^{2r}\dd t
                             \ll_{r,W}1 .
\end{equation}
\end{thm}

For $\beta=1$, the mean square of the error has a lower
bound as well. In fact, combining \eqref{eq:moll} with the unconditional
lower bound of Radziwi\l\l\ \cite[Theorem~1]{Rad} gives, under RH,
\begin{equation}\label{eq:rad}
  \frac1T\int_T^{2T}|1-\zeta(s)M_{\theta,1}(s)|^2\dd t
                            \asymp_\theta 1
                   \qquad(\theta>0\ \text{fixed}).
\end{equation}
In the classical short range much more is known. Conrey
\cite{Con}, building on earlier work including \cite{BCH},
obtains the asymptotic $1/\theta$ for $\theta<4/7$.
Farmer \cite{Far} conjectures this asymptotic for every fixed
$\theta>0$. See \cite[p.~1]{Rad} for both statements. Our
upper bound gives no decay as $\theta$ grows.
The distinction between the two weights in Theorem~\ref{thm:moll}
matters. The linear weight has a corner at its upper endpoint.
We handle it by retaining the difference between two shifts
until after the prime sums have been estimated.

\subsect{A single length}
Here is another example at length $T^2$.
Theorem~\ref{thm:high} below gives, under RH,
\[
   \frac1T\int_T^{2T}\bigg|\sum_{n\le T^2} f(n)n^{-it}\bigg|^{10}\dd t
                                  \ll T^{10}(\log T)^{16}.
\]
It gives a bound for the normalized $p$th moment with logarithmic
exponent $(p/2-1)^2$ for every real order $p>4$ and every
fixed power length with a smooth cutoff in $n/X$.
For a sharp cutoff the range depends on $p$. We pass from
integer to real orders without an extra logarithmic power
by inserting two opposite powers of a formal Euler product
and applying Cauchy's inequality.

\subsect{Logarithmic averages of partial sums}
Here is a further consequence of keeping the small primes in
the proof. Write $x=\e^u$ and
\[
  D_t(u)=x^{-1/2}\sum_{n\le x} f(n)n^{-it}.
\]
\begin{thm}\label{thm:typical}
Assume RH. Fix $0<a<b$ and put
\[
      E_t=\frac1L\int_{aL}^{bL}|D_t(u)|^2\dd u .
\]
Then
\[
   \frac1T\int_T^{2T} E_t\dd t\ll_{a,b}1,\qquad
   \frac1T\int_T^{2T} E_t^r\dd t=o(1)\qquad(0<r<1).
\]
\end{thm}

The exponent $a$ may exceed one. For example, for most $t$
in $[T,2T]$ the average of $|D_t(u)|^2$ over
$T^{3}\le \e^u\le T^{4}$, in logarithmic measure, is small.
By concavity the assertion for $E_t^r$ also gives the vanishing
of the joint average of $|D_t(u)|^{2r}$.

The question of low moments beyond the size of the family
appears explicitly in Harper \cite[(1.2) and the preceding
discussion]{Har}. His predictions for $\mu$ are quantitative
and concern each length. His Theorem~3 treats multiplicative
weights, including $\mu$, in character sums up to the prime
modulus. For lower bounds for short sums see
\cite{HarperShort}. See also his random model \cite{Random} and the work
of Hamdan, Leung and Wong \cite{HLW} on Hecke eigenvalue sums.
Here the averaging over $u$ allows us to use Plancherel before
estimating the prime sums. A bounded interval of $u$ can be
exceptional.

\subsect{The argument}
The weights we first use are smooth on the scale of
$v_n=\log n/L$. At a prime with $v_p\asymp1/h$, the explicit
formula and positivity on the zeros replace a sum of primes
by a constant of order $h$ and a polynomial supported on
$v_p\le\delta/h$. This applies to the primes in a fixed
range of exponents. Applying it all the way down to $p=2$
would lose control of the constant.

Instead we keep the product over the small primes and cut
its total length. When we change the dividing point, a term
affected by this cut either has many factors in a single
prime block or already has large length in the smaller primes.
In the first case we keep some copies of the block in the
mean square. In the second we change the weights slightly
at the smaller primes. Both give a summable saving.
Sections~\ref{sec:families}--\ref{sec:cutoff} prove the resulting
mean value estimate. Sections~\ref{sec:heights}--\ref{sec:long}
apply it to short intervals and mollification.
Section~\ref{sec:high} treats high moments at a single length.
Sections~\ref{sec:small} and \ref{sec:angular} exploit the
distribution at finitely many primes to prove
Theorem~\ref{thm:typical} and its analogues for Dirichlet and
angular Hecke characters.

All deductions here are stated with their zero hypotheses.
We discuss recent work on those hypotheses in
Section~\ref{sec:families}. Throughout, $\log$ denotes the
natural logarithm. All powers bounding lengths, conductors
and heights are fixed before the limit.

\section{Shifted products}\label{sec:families}

\subsect{Three averages}
Take $T\ge 3$ tending to infinity. In each of the following
cases $\E$ denotes the indicated average. The parameter $B>0$
is fixed. In the first two cases put $d_q=\vph(q)/q$, where
$\vph$ is Euler's totient, and write $\chi_0$ for the
principal character.
\begin{description}
\item[\(\V\).] Fix $q\le T^B$ and a Dirichlet character
$\chi\bmod q$, possibly principal. Take $T^{-1}\int_T^{2T}\dd t$.
\item[\(\cX\).] Set $T=q$, fix $|t|\le T^B$ and take
$\vph(q)^{-1}\sum_{\chi\bmod q,\ \chi\ne\chi_0}$.
\item[\(\mg\).] Take $T^{-1}\sum_{1\le k\le T}$ over integers,
and fix $|t|\le T^B$. On nonzero ideals of $\Z[i]$ put
$\xi_k((z))=\exp(4ik\arg z)$. An ideal is primitive if it has
a generator with coprime coordinates.
\end{description}
The use of $\vph(q)$ in $\cX$ is convenient when we later add
the principal character to a sum of squares.

In $\V$ and $\cX$ we assume that the nontrivial zeros of the
primitive Dirichlet functions inducing the characters in the
average have real part $1/2$. We call the hypothesis for all
primitive Dirichlet characters GRH. For $q=1$ it suffices to
assume RH. In $\mg$ we assume
\begin{equation*}\tag{A}\label{eq:A}
 \text{the zeros of the completed } L(s,\xi_k)
   \text{ have real part } 1/2 \text{ for every }k\ge1 .
\end{equation*}
We keep these inputs explicit. For recent work on the first
hypothesis see Alp\"oge and the associated Lean project
\cite{Alpoge}. For \eqref{eq:A} see the symmetric-power
statement of OpenAI \cite[Theorem~1.3]{OAI386} and the deduction
using the curve $y^2=x^3-x$ in Chandler \cite[Theorem~A]{Chandler}.
The powers needed for that deduction go beyond the scope
of the formalization described in \cite{OAI386}.

\subsect{Coefficients and shifts}
For each $1\le j\le l$ choose $c_j\in\C$ and a multiplicative
function $a_j$ given by one of the local power series
\begin{equation}\label{eq:coeff}
   \sum_{\nu\ge0}a_j(p^\nu)z^\nu=(1-z)^{-c_j}
                 \quad\text{or}\quad (1+z)^{c_j}.
\end{equation}
All series have constant term one and we use the expansion at
zero. Both give $a_j(p)=c_j$. For $c_j=-1$ they give $\mu$
and $\lambda$, respectively. In either Dirichlet family take
\begin{equation}\label{eq:poly}
 D_j=\sum_n a_j(n)\chi(n)n^{-1/2-it-iu_j}W_j(v_n),
   \qquad |u_j|\le T^{1/4},\qquad v_n=\frac{\log n}{L}.
\end{equation}
All weights in the exponent are in $C^\infty_c(\R)$ unless
specified otherwise. For $f$ fixed and in the angular family put
\begin{equation}\label{eq:angpoly}
 F_k(t)=\sum_{\n\ {\rm primitive}}
      f(n)\xi_k(\n)n^{-1/2-it} W(v_n),\qquad n=\mathrm N\n .
\end{equation}

Let $Z(t)$ denote the underlying formal series in
\eqref{eq:angpoly} before applying $W$. Write $[Z]_J$ for
multiplication of each monomial of norm $n$ by $J(v_n)$.
In a product of formal series the norms multiply, even if
the phase variables cancel. In particular
$F_k(t)=[Z(t)]_W$. For real $c_j$ take
\[
  D_j=[Z(t+u_j)^{c_j}]_{W_j},\qquad |u_j|\le T^{1/4},
\]
using powers of the Euler factors at their constant term one.
Put
\begin{equation}\label{eq:angcoeff}
  C_p=\sum_j c_j p^{-i(t+u_j)},\qquad
  D_p^*=\sum_j c_j p^{-2i(t+u_j)},\qquad
  U_p=2|C_p|^2+2\Re(C_p^2-D_p^*).
\end{equation}

\begin{thm}\label{thm:main}
With the hypotheses for the respective families, in $\V$ and
$\cX$ one has
\begin{equation}\label{eq:sh}
  \E\bigg|\prod_{j=1}^l D_j\bigg|^2
       \ll \exp\bigg(\sum_{\substack{p\le T\\p\nmid q}}
                  \frac1p\bigg|\sum_{j=1}^l c_j p^{-iu_j}\bigg|^2\bigg).
\end{equation}
In $\mg$ one has
\begin{equation}\label{eq:ang}
   \E\bigg|\prod_{j=1}^l D_j\bigg|^2
       \ll \exp\bigg(\sum_{\substack{p\le T\\p\equiv1\bmod4}}
                     \frac{U_p}{p}\bigg).
\end{equation}
Constants may depend on $l,B$, the $c_j$ and the weights.
They are uniform for weights in a bounded subset of the smooth
functions with support in a fixed compact set.
\end{thm}

For a single Dirichlet polynomial with coefficients $f(n)\chi(n)$,
\eqref{eq:sh} gives $O(d_q L)$ by Mertens' theorem. In fact
\begin{equation}\label{eq:dq}
     \sum_{p\le T,\ p\nmid q}\frac1p
                     =\log L+\log d_q+O_B(1).
\end{equation}
Primes dividing $q$ above $T$ contribute $O_B(1)$.
At the other extreme, if all shifts coincide and
$\sum c_j=0$, the bound in \eqref{eq:sh} is constant.
In $\mg$, \eqref{eq:ang} gives $\E|F_k(t)|^2\ll L$
since $c_1=1$, $l=1$ gives $U_p=2$. With fractional powers
the term $2\Re(C_p^2-D_p^*)$ can change the order of magnitude.
For comparison with shifted moments of $L$-functions see
\cite{HarMom,Curran,Szabo,Gao}. The series here include
reciprocals and are truncated at lengths that may greatly
exceed the size of the family. We never estimate a negative
moment of the full $L$-function on the critical line.
For negative moments of zeta to the right of that line see
Bui and Florea \cite{BuiFlorea}, Bui, Florea and Heycock
\cite{BuiFloreaHeycock} and Sun \cite{SunNegative}.

\subsect{One total weight}
Here and below define
$\wh J(b)=\int J(v)\e^{-ibv}\dd v$ with inversion measure
$\dd b/(2\pi)$.
First use a single smooth weight
$W$ in $v_{n_1}+\cdots+v_{n_l}$. Use $Z$ for the formal Euler
product obtained by multiplying the underlying series of
the $D_j$ before any cutoff, including in the angular case
where it means $\prod_j Z(t+u_j)^{c_j}$.
Write
\[
  \cU=\begin{cases}
  \displaystyle\sum_{p\le T,\ p\nmid q}
      \frac{|\sum_j c_j p^{-iu_j}|^2}{p},
                         &\V,\ \cX,\\
  \displaystyle\sum_{p\le T,\ p\equiv1\bmod4}U_p/p,
                         &\mg.
  \end{cases}
\]
We will prove
\begin{equation}\label{eq:single}
           \|[Z]_W\|_2\ll\exp(\cU/2),\qquad
           \|G\|_2=(\E|G|^2)^{1/2},
\end{equation}
allowing shifts of size $2T^{1/4}$.

To see that this suffices, insert a total weight equal to one
on the sum of the nonnegative parts of the supports of the
$W_j$. Separate those $W_j$ by Fourier inversion. At frequencies
$b_j$ the shifts become $u_j-b_j/L$. The portion with some
$|b_j|>T^{1/4}$ is smaller than any power of $T^{-1}$ by
rapid decay. Indeed the total weight still bounds the length
by a fixed power of $T$. In the Dirichlet case $|a_j(n)|$ is bounded by the
coefficient of $n^{-s}$ in $\zeta(s)^m$ for some fixed integer
$m$. The local description below gives a polynomial bound
on absolute coefficients also in $\mg$. For the remaining shifts, writing $\cU'$ for their exponent,
\begin{equation}\label{eq:perturb}
 |\cU'-\cU|\ll \sum_{p\le T}\frac{\min(1,v_p\sum_j|b_j|)}p
                    \ll \log(2+\textstyle\sum_j|b_j|).
\end{equation}
Split at $v_p=(1+\sum_j|b_j|)^{-1}$ and use Chebyshev's bound
on one side and Mertens' theorem on the other. The resulting
power of $2+\sum_j|b_j|$ is absorbed by the Fourier transforms.
Minkowski's inequality gives both conclusions.

\subsect{Local variables}
In $\V,\cX$ take $x_p=\chi(p)p^{-it}$ for $p\nmid q$ and
$z_p=p^{-1/2}$. The local factor $Z_p(z_p)$ is the product
in \eqref{eq:coeff} with $z$ replaced in the $j$th factor by
$x_p p^{-iu_j}z_p$. Its linear term is
$x_p(\sum_j c_j p^{-iu_j})z_p$. The coefficient of $z^\nu$
in $\log Z_p(z)$ is $O(1/\nu)$ in absolute value, and in
$Z_p(z)$ itself it is $O((1+\nu)^C)$ for some fixed $C$.

In $\mg$ take one Gaussian prime $\pi_p$ above each
$p\equiv1\bmod4$, and write
$x_p=\xi_k((\pi_p))$, $S_p=x_p+\ov{x_p}$, $z_p=p^{-1/2-it}$.
Primitivity allows a positive power of just one of the two
primes over $p$, so
\begin{equation}\label{eq:local}
 Z_p(z)=1+\sum_{\nu\ge1} f(p^\nu)(x_p^\nu+\ov{x_p}^\nu)z^\nu
  =\begin{cases}
        1-S_p z,& f=\mu,\\[2pt]
        (1-z^2)/(1+S_p z+z^2),& f=\lambda.
    \end{cases}
\end{equation}
There is no inert factor. The remaining factor is
$1-(-1)^k2^{-1/2-it}$. For the product of shifted powers
let $Z_{\rm ram}$ be the product of the corresponding powers
of this last factor. Use $Z_p$ from now on for the combined
local series, with the shifts incorporated into the argument
of each factor. In the Dirichlet families
put $Z_{\rm ram}=1$. From now on an unrestricted product over
$p$ in the proof of \eqref{eq:single} uses the allowed primes
of the family, excluding the angular ramified factor.

We shall compare the averages with the probability space
on which the $x_p$ are independent uniform points of $\T$,
the complex unit circle. Use an independent uniform sign
for $(-1)^k$ in $\mg$, and denote this expectation by
$\E_\T$. The choice of $x_p$ in $\cX$ incorporates a fixed
phase, possibly depending on $T$, which leaves this measure
invariant.

In the angular case the degree-one term of the combined
series is $-S_p C_p/\sqrt p$. In degree two the coefficient
of the constant phase, including the factor $1/p$, is
\begin{equation}\label{eq:constant}
                  (C_p^2-D_p^*)/p .
\end{equation}
Indeed, the original terms in degree two in \eqref{eq:local}
have zero constant phase. The logarithm introduces
$-S_p^2D_p^*/(2p)$ and exponentiation adds $S_p^2 C_p^2/(2p)$.
Now $\E_\T S_p^2=2$. Thus the coefficient of $1/p$ in
the local mean square is $U_p$, which need not be positive.
The sums of absolute coefficients of the angular series
in degree $\nu$ are $O(2^\nu(1+\nu)^C)$, by the binomial
series in \eqref{eq:local}. In particular the total up to
norm $T^A$ is polynomial in $T$ for $A$ fixed, as is seen
also by absolute convergence after multiplication by $n^{-2}$.

\section{Short majorants for sums over primes}\label{sec:prime}

Write $X_p=x_p$ in the Dirichlet families and $X_p=S_p$ in
the angular family. These variables are functions of the
averaging parameter. In particular $x_p$ in $\V$ already
contains $p^{-it}$.

\begin{lem}\label{lem:block}
Fix $b\in C^\infty_c((0,\infty))$, $\delta>0$ and take
$1\le h\le 8L/\log L$. Under the zero hypothesis of the
family, for $|\tau|\le T^{1/2}$ the block
\begin{equation}\label{eq:block}
         P_h(\tau)=\sum_p b(hv_p)X_p z_p p^{-i\tau}
\end{equation}
satisfies
\begin{equation}\label{eq:short}
 |P_h(\tau)|\ll h+|R_h|,\quad
 R_h=\sum_{v_p\le\delta/h}
         \frac{\alpha_p x_p+\beta_p\ov{x_p}}{\sqrt p},
 \qquad |\alpha_p|+|\beta_p|\ll h v_p .
\end{equation}
The coefficients are independent of the averaging parameter.
Constants may depend on $b,\delta,B$. The assertion also holds
for a fixed linear combination of such blocks with different
shifts, allowing a different $R_h$ for each summand.
\end{lem}

\begin{proof}
Put $Y=L/h$, $\omega=t+\tau$, and take a Schwartz function
$F$ with smooth compactly supported Fourier transform.
Write $\rho=1/2+i\gamma$ for the zeros with multiplicity.
For a primitive Dirichlet character $\eta$ inducing $\chi$,
or for $\eta=\xi_k$, the explicit formula gives
\begin{align}
  \sum_\gamma F(Y(\gamma-\omega))
   ={}& O_F\bigg(\frac{\log(3+q_*+|\omega|)}{Y}\bigg)
       +\mathcal P_F \notag\\
   &-\frac1{2\pi Y}\sum_{\mathfrak d}\frac{\Lambda(\mathfrak d)}{\sqrt d}
   \big\{\eta(\mathfrak d)d^{-i\omega}\wh F(\log d/Y)
      +\ov{\eta(\mathfrak d)}d^{i\omega}\wh F(-\log d/Y)\big\}.
                                                       \label{eq:explicit}
\end{align}
For Dirichlet characters the indices are positive integers,
$d=\mathfrak d$ and $q_*$ is the conductor. For $\xi_k$ they
are nonzero integral ideals, $d=\mathrm N\mathfrak d$,
$\Lambda$ is the von Mangoldt function on ideals, and we take
$q_*=k$ in the error term. The pole term $\mathcal P_F$ vanishes
except for the primitive character of conductor one.

For clarity, \eqref{eq:explicit} follows by integrating the
logarithmic derivative of the completion against
$F(Y((s-1/2)/i-\omega))$ on the lines $2$ and $-1$, and using
the functional equation on the latter. One may take horizontal
sides tending to infinity away from the ordinates of the zeros,
by the usual local partial fraction estimate
\cite[Chapter~5]{IK}. For each fixed set of parameters the test
decays faster than any power there. Moving the two gamma integrals
to $1/2$ and applying Stirling gives the displayed error. In
the Gaussian case the factor is
$\pi^{-(s+2k)}\Gamma(s+2k)$, as in \cite[(2.1)]{HLR}.
The two absolutely convergent prime power expansions on the
right give the two Fourier transforms, by shifting termwise
to $1/2$. When present, the pole term is the sum of the tests
at $0$ and $1$. This occurs only in $\V$, where $|\omega|\asymp T$.
If $\wh F$ has support in $[-C,C]$, Fourier inversion and $j$
integrations by parts bound each value by
$O_{F,j}(\e^{CY/2}(1+|\omega|)^{-j})$. Thus the pole term is
negligible. In particular the first line of \eqref{eq:explicit}
costs $O_{F,B}(h)$.

Take $\wh F(v)=b(v)/v$ for $v>0$ and zero otherwise. The
first powers of degree-one primes give $-P_h(\tau)/(2\pi)$,
up to the ramified factor and the deletion of primes of $q$.
With either test used here those deletions cost
\[
          \ll \sum_{p\mid q}\frac{\log p}{Y\sqrt p}\ll_B h .
\]
In the angular case conjugate prime ideals give the sum $S_p$.
The prime squares and the primes of degree two together cost
$O(Y^{-1}\sum_{p\le \exp(CY)}(\log p)/p)=O(1)$.
Terms of total degree at least three are absolutely summable.

Choose a nonnegative Schwartz function $G$ on $\R$ with
$\wh G$ supported in $[-\delta,\delta]$ and $G\ge|F|$.
For instance start with the squared modulus of a Schwartz
function with spectrum in $[-\delta/2,\delta/2]$, dilated
and scaled so the square is at least one on $[-1,1]$.
Sum its integer translates, multiplying the translate at $j$
by $\sup_{[j-1,j+1]}|F|$. The rapid decay of these coefficients
preserves smoothness of the Fourier transform.
The ordinates $\gamma$ are real by hypothesis. Hence
\[
     \bigg|\sum_\gamma F(Y(\gamma-\omega))\bigg|
              \le\sum_\gamma G(Y(\gamma-\omega)).
\]
Apply \eqref{eq:explicit} to $G$. Its degree-one terms have
the support and coefficient bounds in \eqref{eq:short}.
Once $x_p,\ov{x_p}$ have been extracted, only the fixed shifts
and the transforms of the tests remain. This proves the lemma.
\end{proof}

\subsect{Passing to the torus}
The next observation will be used only after applying
Lemma~\ref{lem:block}. In a monomial in $x_p,\ov{x_p}$ count
a cost $p$ for each occurrence of a variable and $2$ for the
ramified sign in $\mg$, multiplying the costs. Cancellation
of a phase can only reduce the required cost.

\begin{lem}\label{lem:transfer}
Let $J$ be a polynomial in these phases, nonnegative on the
torus (and for both signs in $\mg$). Suppose each monomial
has cost at most $T^{1/2}$ and the sum of the absolute
coefficients is $O(T^C)$ with $C$ fixed. Then
\[
            \E J\ll \E_\T J + O_{C,D}(T^{-D})
\]
for each fixed $D$. For any fixed trigonometric polynomial
in finitely many of the phases, its family average tends to
its torus average with error $o(1)$, provided the indicated
primes are allowed.
\end{lem}

\begin{proof}
In $\cX$ first add the principal character. Orthogonality
imposes $m\equiv n\bmod q$ with $mn\le q^{1/2}$, so $m=n$.
For a fixed polynomial the omitted character costs $o(1)$.
In $\V$ majorize the interval by a fixed smooth nonnegative
weight at scale $T$. A nondiagonal term has frequency
$\log(m/n)$ of absolute value $\gg T^{-1/2}$. Repeated
integration by parts absorbs any fixed power of $T$.

In $\mg$ use a smooth majorant of $[0,1]$ at scale $T$ and
sum over all integer $k$ with this weight. Each phase is
$\exp(4ik\arg z)$ for a Gaussian integer $z$ of norm at most
$T^{1/2}$. A constant phase means $z$ lies on an axis.
Unique factorization then pairs the factors over each split
prime and makes the power of $1+i$ even. This is precisely
the constant term on the torus with its independent sign.
Otherwise the distance in angle to the nearest axis is
$\gg T^{-1/4}$, and Poisson summation gives the desired
decay. For a fixed polynomial one can integrate or sum each
nonconstant phase on the original interval directly.
\end{proof}

No hypothesis on zeros at $k=0$ is needed. The extension to
all $k$ in Lemma~\ref{lem:transfer} takes place on a nonnegative
polynomial of short length.

\section{A moment with the small primes retained}\label{sec:moment}

Fix $A\ge4$ with $W$ supported to the left of $A$.
We may replace $z_p$ in $Z$ by $\rho(v_p)z_p$, where $0\le\rho\le1$
is smooth, equals one on $[0,A]$ and vanishes on $[A+1,\infty)$.
This leaves $[Z]_W$ unchanged. Choose a smooth nonincreasing
function $\kappa$ on $[0,\infty)$, equal to one on $[0,1]$
and zero on $[2,\infty)$. For dyadic $H$ with
$1\le H\le 8L/\log L$ set
\begin{equation}\label{eq:bdef}
  B_H=Z_{\rm ram}\prod_p Z_p\big(\kappa(Hv_p)z_p\big),
     \qquad A_H=Z/B_H .
\end{equation}
The quotient is taken as a formal series. All local logarithms
used below converge absolutely on the unit circles for the
phase variables. In particular $2/\sqrt{5}<1$ at the smallest
split prime for the first factor in \eqref{eq:local}.

\subsect{Linear and higher terms}
Write
\[
 A_H=\exp(P+R),\qquad B_H/B_{2H}=\exp(Q+U),
\]
where $P,Q$ are the terms of degree one at each prime in the
respective logarithms. We use the second equality when
$2H\le8L/\log L$. In $Q$ the coefficient at the prime has
the factor $\kappa(Hv_p)-\kappa(2Hv_p)$. Write $P=\sum_h P_h$
by using
\begin{equation}\label{eq:telescope}
 \rho(v)-\kappa(Hv)=\rho(v)-\kappa(v)
              +\sum_{1\le h<H}\big(\kappa(hv)-\kappa(2hv)\big)
\end{equation}
with dyadic $h$, combining the first term with $h=1$.
Thus $P_h$ is a fixed linear combination of blocks as in
Lemma~\ref{lem:block}, supported on
$1/(2h)\le v_p\le (A+1)/h$. In $Q$ one has
$1/(2H)\le v_p\le2/H$.

For a series $J$ let $\mathcal A(J)$ be the sum of the absolute
values of its coefficients in the norm and phase variables,
including the weights $n^{-1/2}$. For $\gamma\ge0$ use
$J^{(\gamma)}$ to denote multiplication of its terms by
$H^{\gamma H v_n}$, with $H$ understood. Uniformly for
$0\le\gamma\le 1/1000$,
\begin{equation}\label{eq:largeabsolute}
     \mathcal A(R)\ll\log(2H),\qquad
     \mathcal A(U^{(\gamma)})\ll H^{4\gamma}.
\end{equation}
Indeed, for $R$ only primes with $v_p\ge1/H$ occur. At each
the terms of degree at least two have total size $O(1/p)$.
This follows in the angular case from the bound $O(2^\nu)$
for the sum of absolute coefficients of the local logarithm
in degree $\nu$ and $p\ge5$. For $U$ we have $p\ge L^{1/16}$
and the multiplier in degree $\nu$ is at most $H^{2\gamma\nu}$.
Summing the geometric majorant from degree two gives
$O(H^{4\gamma}/p)$. Mertens' theorem gives \eqref{eq:largeabsolute}.
The corresponding bounds for the exponentials follow by
exponentiating the right sides with their implied constants.

\subsect{The degrees which can occur}
Put
\[
           \sigma=1/100,\qquad E=4(A+2),\qquad 0<2E\delta<1/20.
\]
In expanding $\exp(P+Q)$ with the final cutoff $W$, we need
only use terms $\prod P_h^{r_h} Q^m$ with
\begin{equation}\label{eq:budget}
                \sum_h r_h/h + m/H\le E.
\end{equation}
In fact each occurrence contributes at least $1/(2h)$ or
$1/(2H)$ to the total exponent, and all other contributions
are nonnegative. It is important to impose this restriction
before separating the final cutoff by Fourier inversion.

\begin{lem}\label{lem:mixed}
Let $\omega$ be smooth, supported to the left of $3\sigma$,
and put
\[
  B'=[B_{2H}^{(\gamma)}]_\omega
       \quad\text{or}\quad B'=[B_H]_\omega .
\]
Allow an additional factor $\exp(i\alpha v_n)$ on the terms
of $B'$, with $\alpha$ real.
For integers $0\le r\le\min(m,H/100)$, subject
to \eqref{eq:budget},
\begin{equation}\label{eq:mixed}
   \bigg\| B' Q^m\prod_h P_h^{r_h}\bigg\|_2
   \le (2+|\alpha|)^{C_0}\exp\big(\cU/2+O(H)\big)
            (C_1H)^{m+\sum_h r_h}H^{-r/2}.
\end{equation}
Here $C_1$ is fixed. Each block may carry an additional
factor $n^{i v}$ on its terms, $|v|\le T^{1/3}$,
with different $v$ for different blocks. The constants can
depend on $\omega$. For $B'=1$ one has the same bound
with $\alpha=0$ and $\cU$ replaced by zero.
\end{lem}

\begin{proof}
Keep $r$ copies of $Q$ unaltered. Use Lemma~\ref{lem:block}
on every other copy of $Q$ and on each $P_h$. The shifts in
\eqref{eq:poly}, even after the indicated translations, are
within $T^{1/2}$ when $T$ is sufficiently large. On squaring
the majorants we may replace each by a constant times a sum
of $h^2$ and a fixed number of $|R_h|^2$, with $h=H$ for $Q$.
This leaves a product of nonnegative polynomials times
$|B'Q^r|^2$. The cost of a monomial is bounded by
\[
             T^{6\sigma+4r/H+2E\delta}<T^{1/2}.
\]
The total absolute mass before the transfer, with the
length cutoff still imposed on $B'$, is polynomial in $T$.
Indeed,
each linear block costs at most $T^{C/h}(1+L)^C$ in that norm,
including any constant used in the majorant. Use \eqref{eq:budget}
and $H\log L\le 8L$. The same polynomial bound for $B'$
follows from the polynomial bounds on absolute coefficients and
\begin{equation}\label{eq:tilt}
             \gamma H\log H/L\le1/80
\end{equation}
for large $T$. Hence Lemma~\ref{lem:transfer} applies.

On the torus we retain the signs in $B'$. Only now do we
separate $\omega$ by Fourier inversion. At frequency $w$
we have the full product $B_{2H}^{(\gamma)}$ or $B_H$
with an additional factor $\exp(i(\alpha+w)v_n)$, which
we denote by $B^*(w)$. The local series are absolutely
convergent, so Cauchy's inequality gives
\[
       |B'|^2\ll_\omega\int_\R|\wh\omega(w)|\,|B^*(w)|^2\dd w.
\]
We claim
\begin{equation}\label{eq:mass}
   \E_\T|B^*(w)|^2
       \le (2+|\alpha+w|)^{C_3}\exp(\cU+O(H)).
\end{equation}
Write $\tau_p=\kappa(2Hv_p)H^{\gamma H v_p}/\sqrt p$
in the first case, and $\tau_p=\kappa(Hv_p)/\sqrt p$ in the
second. In the Dirichlet families the local squared norm is
\[
    1+\bigg|\sum_j c_jp^{-iu_j}\bigg|^2\tau_p^2+O(\tau_p^4).
\]
In the angular family it is
$1+U'_p\tau_p^2+O(\tau_p^3)$ by \eqref{eq:constant}, where
$U'_p$ uses the common translation $-(\alpha+w)/L$ of the
heights. The ramified factor is bounded. By \eqref{eq:tilt},
$\sum_p\tau_p^3\ll1$ and even at $p=5$ we have
$2\cdot 5^{-1/2+1/80}<1$, so the local errors are uniform.

Before inserting the extra power of $H$, the sum of the
quadratic terms differs from the translated exponent by
$O(\log(2H))$. Indeed only primes with $1/(2H)\le v_p\le2$
can contribute to the difference, and the prime coefficients
are bounded. This argument allows either sign of $U'_p$.
The change due to the extra weight costs
\[
     \ll\sum_{v_p\le1/H}\frac{H^{2\gamma Hv_p}-1}{p}
         \ll H^{2\gamma}\log(2H)
\]
by Chebyshev's bound. Removing the translation by
\eqref{eq:perturb} proves \eqref{eq:mass}.

Normalize $|B^*(w)|^2$ to a probability density. The primes are
still independent and the mean of each $x_p$ is $O(\tau_p)$,
by the local series, with zero mean outside the product.
The normalizing factors are bounded below uniformly, by the
expansions for large $p$ and by nonvanishing of the factors
on compact subdisks of convergence for the remaining primes.
On its support $\tau_p\ll H^\gamma/\sqrt p$. Each remaining
linear polynomial, whether $Q$ or an $R_h$, has coefficients
bounded by $b_p/\sqrt p$
in both orientations, where
\[
                  \sum_p (b_p+b_p^2)/p\ll1,\qquad b_p\ge0 .
\]
This follows from the support of $Q$ and \eqref{eq:short}.
Thus its mean has modulus $O(H^\gamma)$, and its $2j$-norm
is $O(H^\gamma+\sqrt j)$ for $j\ge1$, by Hoeffding's inequality
applied to the centered real and imaginary parts.
Use H\"older at total order $2(m+\sum r_h)\le 2EH$
if this is positive. Each of the $r$ retained copies costs
$O(\sqrt H)$ in norm and each of the others costs at most
$O(H)$, including the constant terms in the majorants.
Combining with \eqref{eq:mass} and integrating against
$|\wh\omega(w)|$ proves \eqref{eq:mixed}. For $B'=1$ use
the original uniform measure throughout.
\end{proof}

After division by the factorials, the large power of $C_1H$
in \eqref{eq:mixed} costs only $\exp(O(H))$ in the sum.
Indeed insert the factor
$\exp(EH-m-\sum_h Hr_h/h)\ge1$ under \eqref{eq:budget}.
Summing freely now gives
\begin{equation}\label{eq:factorials}
 \sum_{\eqref{eq:budget}}
     \frac{(C_1H)^{m+\sum r_h}}{m!\prod_h r_h!}
 \le \exp\bigg(EH+C_1H\bigg(\e^{-1}+
                        \sum_h\e^{-H/h}\bigg)\bigg)
 =\exp(O(H)).
\end{equation}
The sum over $h$ is bounded since the scales are dyadic.

\section{Removing the cutoff on the small product}\label{sec:cutoff}

Choose $\psi\in C^\infty_c(\R)$ equal to one on $[0,\sigma]$
and zero on $[2\sigma,\infty)$. Define
\begin{equation}\label{eq:approx}
       F=[A_H B_H]_W=[Z]_W,\qquad
       F_H=[A_H[B_H]_\psi]_W .
\end{equation}
The cutoff on $B_H$ makes Lemma~\ref{lem:mixed} available.
We will need the error of this approximation as well as a
bound for $F$.

\begin{prop}\label{prop:small}
There is a constant $a_0>0$ such that for every sufficiently
large fixed dyadic $H$,
\begin{equation}\label{eq:limit}
      \limsup_{T\to\infty}\ \sup
       \e^{-\cU/2}\|F-F_H\|_2 \ll \exp(-a_0 H\log H).
\end{equation}
The supremum is over the allowed parameters with the fixed
bounds of Theorem~\ref{thm:main}. Also
\begin{equation}\label{eq:approxbd}
         \|F_H\|_2\le\exp(\cU/2+O(H))
                  \qquad(1\le H\le 8L/\log L).
\end{equation}
\end{prop}

\begin{proof}
For \eqref{eq:approxbd}, expand $\exp(P)$ under the degree
restriction \eqref{eq:budget} with $m=0$. Keep $\exp(R)$
and $[B_H]_\psi$ intact. Separate $W$ by Fourier inversion,
use $\mathcal A(\exp R)\le\exp(O(\log(2H)))$, and apply
\eqref{eq:mixed} and \eqref{eq:factorials} to the remaining
factors. The same proof gives the bound for $[A_H]_{W(\cdot +b)}$
with $\cU$ replaced by zero, uniformly for $0\le b\le A$. We justify the frequency
truncations below.

\subsect{A single change of scale}
For $2H\le8L/\log L$ we have
$A_{2H}=A_H\exp(Q+U)$ and $B_H=\exp(Q+U)B_{2H}$.
Expand $\exp(P)$ and $\exp(Q)$ subject to \eqref{eq:budget}.
Write $w,b,d,u$ for the log norms divided by $L$ coming
from $A_H,B_{2H},Q^m,\exp U$, respectively. The multiplier
in $F_{2H}-F_H$ is exactly
\begin{equation}\label{eq:diff}
     W(w+b+d+u)\big(\psi(b)-\psi(b+d+u)\big).
\end{equation}
The multiplier vanishes for $b>2\sigma$. All four variables
are nonnegative, so smooth factors equal to one on $[0,A]$
and supported in $[-1,A+1]$ in each variable can be inserted.
On $B_{2H}$ insert a separate smooth cutoff $\omega(b)$,
equal to one on $[0,2\sigma]$ and zero from $3\sigma$ onwards,
retaining \eqref{eq:diff} in full. No further restriction on
$b$ is used after separation.
The resulting compactly supported multiplier is separated
by Fourier inversion in four variables.

If $m\ge\sigma H/8$, take $r=\lfloor\sigma H/8\rfloor$
in Lemma~\ref{lem:mixed}. Estimate $\exp R,\exp U$ by
\eqref{eq:largeabsolute}. The Fourier transform of the
multiplier has bounded integral norm with any fixed polynomial
weight, so we can absorb the factor in $\alpha$ from
\eqref{eq:mixed}. By
\eqref{eq:factorials} this part of the difference has norm
\[
                 \ll\exp(\cU/2+O(H))H^{-r/2}.
\]
In particular the factorials have already been accounted for
when we use the gain from the $r$ unaltered copies of $Q$.

If $m<\sigma H/8$, then $d\le2m/H<\sigma/4$.
For \eqref{eq:diff} to be nonzero we must have
$b+u\ge3\sigma/4$. Put $\gamma=1/1000$. Multiply the
coefficients of $B_{2H}$ and $\exp U$ by $H^{\gamma H v_n}$,
and the compactly supported multiplier by
\[
      H^{-\gamma H(b+u)}\eta(b+u),
\]
where $\eta$ is smooth, zero below $\sigma/2$ and one above
$3\sigma/4$. This leaves the original expression unchanged.
The integral norm of the new Fourier transform with any
fixed polynomial weight is
$O(H^{C_2-\gamma H\sigma/2})$, by taking a fixed number of
derivatives. The extra cost of $\exp(U^{(\gamma)})$ is at
most $\exp(O(H^{4\gamma}))$. Applying \eqref{eq:mixed} with
$r=0$ and summing as before gives
\[
              \ll\exp(\cU/2+O(H)) H^{C_2-\gamma H\sigma/2}
\]
in norm. Thus for some $a_1>0$, for all sufficiently large $H$,
\begin{equation}\label{eq:step}
          \|F_{2H}-F_H\|_2\ll\exp(\cU/2-a_1H\log H).
\end{equation}

\subsect{Fourier tails}
In these estimates one may stop each Fourier integral at
$|v|\le T^{1/3}$, with error $O_D(T^{-D})$ for any fixed $D$.
Each retained frequency changes a height by at most
$T^{1/3}/L$. To bound the tails, keep \eqref{eq:budget}
and the length restriction on the small product.
The sum of absolute coefficients after separation is bounded
by a fixed power of $T$, by the same calculation as in
Lemma~\ref{lem:mixed}, now for the original linear blocks.
The number of possible degree vectors is also at most a fixed
power of $T$, for example by \eqref{eq:factorials} with
$C_1>E$. Use \eqref{eq:largeabsolute} for the two higher-degree
exponentials. Each fixed derivative of a multiplier is at
most a fixed power of $L$, including after the change of
weight. Arbitrarily many integrations by parts are therefore
available. We may choose $a_1$ small enough to absorb such
errors in \eqref{eq:step}, since $H\log H\le 8L$.

\subsect{The last scale}
Let $H_*$ be the largest power of two at most $8L/\log L$.
The primes of $B_{H_*}$ are at most $\sqrt L$.
Even after multiplication by $n^{1/32}$, its absolute
coefficient sum is at most $\exp(O(\sqrt L))$, by summing
the local series at $p^{-1/2+1/32}$. This choice still gives
$2\cdot 5^{-1/2+1/32}<1$ for the split factors. The terms affected by $\psi$
therefore have total absolute mass
\[
               \ll\exp(-\sigma L/32+O(\sqrt L)).
\]
Fix a term of this tail. Its phase has modulus one and its
log norm simply translates $W$ in the remaining series
$A_{H_*}$. Only translations in $[0,A]$ occur.
The bound at the start of the proof and $H_*=o(L)$,
$|\cU|\ll\log L$ show that
$\e^{-\cU/2}\|F-F_{H_*}\|_2=o(1)$ uniformly.
Summing \eqref{eq:step} finishes the proof.
\end{proof}

Taking a sufficiently large fixed $H$ in
Proposition~\ref{prop:small} proves \eqref{eq:single}, and
hence Theorem~\ref{thm:main}. Notice that $\psi$ was removed
by changing the prime cutoff. At no stage was the total
length restricted to the range of Lemma~\ref{lem:transfer}.

\section{Two heights and one interval of norms}\label{sec:heights}

Write $F(t)=[Z(t)]_W$ for the single polynomial with
coefficients $f$, using \eqref{eq:angpoly} in $\mg$, and
$\sum f(n)\chi(n)n^{-1/2-it}W(v_n)$ in the two other families.
Thus $Z(t)$ now denotes the underlying series with its phase
at height $t$, and $t$ is the averaging variable in $\V$.

\subsect{Arbitrary real moments}
Theorem~\ref{thm:main} suffices to estimate products with
arbitrary positive real powers of the absolute values.
For example, the upper bound for a single angular factor at
height zero tends to zero for every order strictly between
zero and one. We give the argument in
detail since interpolation between nearby orders would
cost a power of the logarithm.

The principle of using a higher moment with auxiliary
Dirichlet polynomials to bound smaller moments is due to
Radziwi\l\l\ and Soundararajan \cite{RSTwists}. Heap,
Radziwi\l\l\ and Soundararajan \cite[Proposition~1]{HRSFrac}
use short polynomials to approximate complementary powers
in their work on zeta. Dong, Wang, Zhang and Zhao \cite[Sections~7 and 8]{DongLow} use Laurent
polynomials that become one at the interpolation point.
Here an exact convolution identity represents the constant one
or a copy of the original polynomial. Each step of Cauchy's
inequality preserves the target local exponent.

\begin{thm}\label{thm:real}
For the $D_j$ of Theorem~\ref{thm:main} and fixed real $r_j>0$,
\begin{equation}\label{eq:real}
           \E\prod_j |D_j|^{r_j}\ll\exp(\cU_{\mathbf r}).
\end{equation}
Here $\cU_{\mathbf r}$ is $\cU$ with $c_j$ replaced by
$r_jc_j/2$ throughout, including in $D_p^*$ in
\eqref{eq:angcoeff}. In particular
\begin{equation}\label{eq:central}
   \E |F(t)|^r\ll_{r,W,B}(d_q L)^{r^2/4}\quad(\V,\cX),\qquad
   \E |F_k(0)|^r\ll_{r,W} L^{r(r-1)/2}\quad(\mg).
\end{equation}
\end{thm}

\begin{proof}
Write $Z_j$ for the formal series underlying $D_j$, so that
$D_j=[Z_j]_{W_j}$. Write $Z_j[v]$ for the result of multiplying
each monomial by $\exp(iv v_n)$, a shift by $-v/L$ in height.
Theorem~\ref{thm:main} is uniform when the powers of the
$Z_j$ vary in a fixed bounded real interval. Indeed all local
coefficient bounds, including the geometric bounds at the
smallest primes, and the constants in the prime majorants
can be taken uniform on such an interval.

We give the notation for one coordinate first and suppress
the subscript $j$. Choose smooth weights $K_1=W$ and $K_0$
with $K_0(0)=1$. Take a fixed smooth weight $J$ equal to one
from zero through the upper end of both supports. All these
weights are compactly supported. Put $D=[Z]_W$ and
$B_d(v)=[Z[v]^d]_J$. For $\delta=0,1$ and any fixed bounded
real $d$,
\begin{equation}\label{eq:split}
      D^\delta=\int_\R\wh K_\delta(v)
           B_{\delta-d}(v)B_d(v)\,\frac{\dd v}{2\pi}.
\end{equation}
Indeed Fourier inversion inserts $K_\delta$ at the log norm
of the product. Where it is nonzero the two factors each
have $J=1$, so the formal series multiply back to $Z^\delta$.
For $\delta=0$ the two opposite powers represent the constant
one. We use $0^0=1$ throughout this argument.

Now put $s_j=r_j/2$. In each coordinate choose $0\le x_j<2$
and $|w_j|\le T^{1/4}$, and set $b_j=s_j-x_j/2$. Write
$B_{j,d}$ for the preceding construction with $Z_j$.
For a fixed constant $C$ to be chosen, let
\[
  M(\mathbf x,\mathbf w)
   =\E\prod_j |D_j|^{x_j}|B_{j,b_j}(w_j)|^2,\qquad
  K=\sup_{\mathbf x,\mathbf w}
  \frac{M(\mathbf x,\mathbf w)}
       {(2+\sum_j|w_j|)^C\exp(\cU_{\mathbf r})}.
\]
This supremum is finite for each $T$ by the polynomial
bounds on absolute coefficients.

In each coordinate take
\[
    \delta=\lfloor x\rfloor,\quad x'=2(x-\delta),
         \quad d=s-x'/2 .
\]
Use \eqref{eq:split} on $D^\delta$, leaving $|D|^{x-\delta}$.
At fixed integration frequencies $\mathbf v$, Cauchy's
inequality gives the square root of the product of
\begin{equation}\label{eq:pairing}
  \E\bigg|\prod_j B_{j,b_j}(w_j)^2
                  B_{j,\delta_j-d_j}(v_j)\bigg|^2
             \quad\text{and}\quad M(\mathbf x',\mathbf v).
\end{equation}
Both copies of each old auxiliary factor go into the first
expectation. After the small translations have been removed,
the power in that expectation is
\[
                       2b+\delta-d=s .
\]
For $|v_j|\le T^{1/4}$, Theorem~\ref{thm:main} and
\eqref{eq:perturb} bound it by
$(2+\sum_j(|w_j|+|v_j|))^{C_0}\exp(\cU_{\mathbf r})$
up to a fixed factor. The shift allowance can be increased
from $T^{1/4}$ to $2T^{1/4}$ in that theorem, since the total
shifts in Lemma~\ref{lem:block} are still less than $T^{1/2}$.
For the second expectation use the definition of $K$ since
$0\le x'_j<2$. The tails with some $|v_j|>T^{1/4}$ are
smaller than any power of $T^{-1}$ by rapid decay and
the polynomial bounds on coefficients. The transforms of $K_0,K_1$ absorb all
fixed powers of $2+\sum_j|v_j|$. The factor involving the old
frequencies is at most $(2+\sum_j|w_j|)^{C_0/2}$ after
Cauchy's inequality. Since $|\cU_{\mathbf r}|\ll\log L$,
integration and division by the normalizer give, for $C\ge C_0$,
\[
                     K\ll 1+\sqrt K,\qquad K\ll1 .
\]
In particular the support of $J$ stays fixed.

To start from an arbitrary order $r$, put $m=\lfloor r\rfloor$,
$x=2(r-m)$ and $b=s-x/2=m-r/2$. If $m\ge1$, use
\eqref{eq:split} on one copy of $D$ with $d=b$.
The factor in the first expectation of Cauchy's inequality
is now $D^{m-1}B_{1-b}(v)$, with total power $m-b=s$.
If $m=0$ use the identity for one, with first factor
$B_{-b}(v)$, of power $s$. In both cases the second
expectation over all coordinates is $M(\mathbf x,\mathbf v)$.
This proves \eqref{eq:real}. For the angular case of
\eqref{eq:central} the single power $r/2$ gives $U_p=r(r-1)$
at $t=0$, so Mertens' theorem in the progression $1\bmod4$
gives the stated exponent. Use \eqref{eq:dq} in the
Dirichlet case.
\end{proof}

\subsect{The two correlations}
Define
\[
 R_q(w)=\sum_{\substack{p\le T\\p\nmid q}}
         \frac{\cos(w\log p)}p,\qquad
 R_*(w)=2\sum_{\substack{p\le T\\p\equiv1\bmod4}}
         \frac{\cos(w\log p)}p.
\]
Use \eqref{eq:real} on two factors of order one.
For $|u|,|v|\le T^{1/8}$ we obtain
\begin{equation}\label{eq:two}
  \E|F(t+u)F(t+v)|
            \ll\sqrt{d_q L}\exp\big(\tfrac12 R_q(u-v)\big).
\end{equation}
Indeed, the two prime coefficients give
$|p^{-iu}+p^{-iv}|^2/4$ before division by $p$.
We used \eqref{eq:dq} for the constant part.

In $\mg$, put $y=t+u$, $z=t+v$. For two half powers in
\eqref{eq:angcoeff} we have
\[
 U_p=1+\cos((y-z)\log p)+\cos((y+z)\log p)
            -\tfrac12\cos(2y\log p)-\tfrac12\cos(2z\log p).
\]
Thus \eqref{eq:real} gives
\begin{align}
  \E|F_k(y)F_k(z)|\ll\sqrt L\exp\big(&\tfrac12 R_*(y-z)
          +\tfrac12 R_*(y+z)\notag\\
          &-\tfrac14 R_*(2y)-\tfrac14 R_*(2z)\big).
                                                     \label{eq:twogauss}
\end{align}

\begin{lem}\label{lem:exp}
Let $R(w)=\sum_\nu a_\nu\e^{i\lambda_\nu w}$ be a finite
sum with $\lambda_\nu\ge0$. Suppose
\[
 \sum_{j\le\lambda_\nu<j+1}|a_\nu|\le C/(1+j),\qquad
 \sum_{\lambda_\nu<J}|a_\nu|\le \log J+C
\]
for integers $j\ge0$, $J\ge1$.
For $0<b<1$, uniformly over all intervals $I$ of length one,
\[
                     \int_I\e^{b|R(w)|}\dd w\ll_{C,b}1.
\]
\end{lem}

\begin{proof}
The terms with $\lambda_\nu\ge J$ have squared integral
$O_C(1/J)$ on $I$. Indeed, majorize by a translated smooth
weight. The Fourier kernel between the $j$th and $j'$th bands
is $O((1+|j-j'|)^{-2})$, giving the required estimate by
$2ab\le a^2+b^2$ on the band masses. For large $V$ take
$J=\lceil\exp((1+b)V/2)\rceil$. The terms below $J$ have
total modulus at most $(1+b)V/2+O_C(1)$. The set on $I$
where $|R|>V$ has measure $O_{b,C}(J^{-1})$ by the squared
integral bound. Integrating the tail proves the claim.
\end{proof}

Both $R_q$ and $R_*$ are real parts of sums to which the
lemma applies, by Chebyshev and Mertens. Thus on every unit
square in $(u,v)$ the exponential in \eqref{eq:two} has
bounded integral. For \eqref{eq:twogauss} apply H\"older
with exponents $3/2,3$ to the two lines of the exponent
after exponentiating each. The two linear maps
$(y,z)\mapsto(y-z,y+z)$ and $(y,z)\mapsto(2y,2z)$ are
invertible, and the coefficient in the lemma is $3/4$
in each coordinate.

\begin{prop}\label{prop:dyadic}
Suppose $0<a\le\log X/\log T\le b<\infty$ with $a,b$ fixed.
For $V\in C^\infty_c((0,\infty))$ one has, under the
respective zero hypotheses,
\begin{align}
 \E\bigg|\sum_n f(n)\chi(n)n^{-1/2-it}V(n/X)\bigg|^2
       &\ll \sqrt{d_q L}&&(\V,\cX),\label{eq:dyad}\\
 \E\bigg|\sum_{\n\ {\rm primitive}} f(n)\xi_k(\n)n^{-1/2-it}V(n/X)\bigg|^2
       &\ll\sqrt L &&(\mg).\label{eq:dyadG}
\end{align}
\end{prop}

\begin{proof}
Insert a smooth weight $W(v_n)$ equal to one on $[0,b+1]$.
Separate $V$ by Fourier inversion in $\log(n/X)$. The two
Fourier transforms after squaring decay rapidly in $u,v$,
so the part outside $|u|,|v|\le T^{1/8}$ is negligible.
Apply \eqref{eq:two} or \eqref{eq:twogauss} and sum over
unit squares using the integral bounds just proved.
\end{proof}

\section{Short intervals and residue classes}\label{sec:intervals}

We give the versions of Theorem~\ref{thm:variance} with a
character. The sums here include the principal character.

\begin{thm}\label{thm:twist}
Let $B>0$. Assume GRH. Uniformly for $q\le X^B$, every
$\chi\bmod q$ and $1\le h\le X^{1-\eps}$,
\begin{equation}\label{eq:twist}
 \int_X^{2X}\bigg|\sum_{x<n\le x+h} f(n)\chi(n)\bigg|^2\dd x
                       \ll_{\eps,B}Xh\sqrt{d_q\log X}.
\end{equation}
For $q\le T^B$ the left side of \eqref{eq:intav} with
$f(n)$ replaced by $f(n)\chi(n)$ is $O_{a,b,B}(d_q L)$.
\end{thm}

\subsect{Small heights}
For use also in the next sections, we give the elementary
consequence of GRH that handles heights too small for our
choice of family size. For $X\ge3$, $q\le X^B$, real $t$
and any $\nu>0$,
\begin{equation}\label{eq:point}
       \sum_n f(n)\chi(n)n^{-1/2-it} J_X(n)
                       \ll_\nu X^\nu(2+|t|)^\nu ,
\end{equation}
where $J_X(n)=V(n/X)$ as in Proposition~\ref{prop:dyadic}
or $J_X(n)=W((\log n)/\log X)$ with $W$ smooth of compact
support. Constants here may also depend on $B,V,W$.

For any fixed $\delta,\eta>0$ under GRH one has
\begin{equation}\label{eq:Linv}
   1/L(s,\chi)\ll_{\delta,\eta}(q(2+|\Im s|))^\eta,
                     \qquad\Re s\ge1/2+\delta .
\end{equation}
Here is a justification. For a primitive character take the
holomorphic logarithm to the right of $1/2$, first multiplying
the zeta function by $(s-1)/(s+1)$ if necessary. Choose the
branch from the Euler product on the right, with the extra
logarithm tending to zero at $+\infty$ in the zeta case.
On the line $2$ this logarithm is bounded. On the line
$1/2+\delta/2$, for $0<\delta<1/2$, it is
$O_\delta(\log(q(2+|\Im s|)))$ by Borel--Carath\'eodory
in disks centered at $2+i\Im s$ reaching $1/2+\delta/4$,
using the classical polynomial growth bound. Interpolate by
the three-lines theorem after multiplying the logarithm by
$\exp((s-i\tau)^2)$ at the target height $\tau$. The exponent
of the logarithmic bound drops strictly below one at
$1/2+\delta$. This proves \eqref{eq:Linv} in the primitive
case. Missing Euler factors cost
$\exp(O(\sum_{p\mid q}p^{-1/2}))=q^{o(1)}$ as $q\to\infty$,
by ordering the primes dividing $q$.

The Dirichlet series of $f\chi$ is $1/L(s,\chi)$ for $\mu$,
and $L(2s,\chi^2)/L(s,\chi)$ for $\lambda$. Its numerator
is bounded on $\Re s=1/2+\delta$. Shift Mellin inversion to
this line. If $W$ is supported below $A$, the Mellin transform
of $J_X$ on $\Re z=\delta$ is bounded by
\[
  \ll_{j,\delta} X^{\max(A,1)\delta}\log X
                          (1+|\Im z|)^{-j}
\]
by integration by parts in the logarithm, with $A=1$ for
the dyadic weight. Taking $\delta,\eta$ sufficiently small
gives \eqref{eq:point}.

\subsect{Combining the heights}
Let $M_\chi(t)$ denote the sum in \eqref{eq:point}. For
any fixed $\alpha>0$ and all $U\ge X^\alpha$ we have
\begin{equation}\label{eq:heightall}
  \int_{-U}^{U}|M_\chi(t)|^2\dd t\ll_{\alpha,B} U\,\mathcal B_X,\qquad
  \mathcal B_X=
  \begin{cases}
       \sqrt{d_q\log X}&\text{for }V,\\
       d_q\log X&\text{for }W.
  \end{cases}
\end{equation}
Use \eqref{eq:point} up to $X^{\alpha/2}$ with $\nu$
small in terms of $\alpha$. On each dyadic interval of heights
between $X^{\alpha/2}$ and $X^{2\max(A,1)+2+\alpha}$ apply
\eqref{eq:dyad} or Theorem~\ref{thm:main} at that scale.
The ratios of logarithms stay in a compact subinterval of
$(0,\infty)$ and $q$ is bounded by a fixed power of the
height. Negative heights follow by conjugation.
At greater heights apply the mean value theorem for Dirichlet
polynomials \cite{MV}. The squared coefficient sum is $O(1)$
for $V$ and $O(d_q\log X)$ for $W$ by the Euler product
over $p\le X^A$, $p\nmid q$. Here and below $d_q\log X\gg_B1$
by Mertens' theorem.

\begin{proof}[Proof of Theorem~\ref{thm:twist}]
For a relative interval $(x,(1+\theta)x]$ first insert the
weight $J_X(n)$ in the sum and denote this weighted sum by
$S_\theta(x)$. Plancherel in $\log x$ applied to
$x^{-1/2}S_\theta(x)$ gives, for $0<\theta\le X^{-\alpha}$,
\begin{align}
  \int_0^\infty|S_\theta(x)|^2\frac{\dd x}{x^2}
  &=\frac1{2\pi}\int_\R |M_\chi(t)|^2
       \bigg|\frac{(1+\theta)^{1/2+it}-1}{1/2+it}\bigg|^2\dd t
       \ll \theta\,\mathcal B_X .                     \label{eq:rel}
\end{align}
Indeed the absolute value of the quotient is
$O(\min(\theta,(1+|t|)^{-1}))$. Apply \eqref{eq:heightall}
up to $1/\theta$ and then on successive dyadic ranges.
For the logarithmic average take $X=T$, $\theta=1/T$ and
$W$ equal to one on $[a,b+1]$. Restrict \eqref{eq:rel}
to $[T^a,T^b]$ and multiply by $T$.

For \eqref{eq:twist} take $V=1$ on $[1/2,6]$, with compact
support in $(0,\infty)$, and use $\alpha=\eps/2$.
For $h\le v\le2h$, split the desired sum as the difference
of the sums on $(x,x+v]$ and $(x+h,x+v]$. Square and
average over $v$. With $y=x$ in the first sum and $y=x+h$
in the second, put $v=y\theta$ and $v=h+y\theta$ respectively.
In either case $\dd v=y\dd\theta$ and $0\le\theta\le 2h/X$.
The weight $V$ is one on the required range. Thus the
integral is bounded by
\[
  \ll \frac{X^3}h\int_0^{2h/X}
         \int_0^\infty |S_\theta(y)|^2
             \frac{\dd y}{y^2}\dd\theta
  \ll Xh\sqrt{d_q\log X}.
\]
This completes the proof, and $q=1$ gives
Theorem~\ref{thm:variance} under RH.
\end{proof}

\subsect{Residue classes}
Averaging \eqref{eq:twist} over all characters gives the same
bound for
\[
  \sum_{a\bmod q}^{*}\int_X^{2X}
    \bigg|\sum_{\substack{x<n\le x+h\\n\equiv a\bmod q}}
                                        f(n)\bigg|^2\dd x ,
\]
where the star denotes reduced classes. For an individual
modulus with $a_0\le\log X/\log q\le b_0$, $0<a_0<b_0$
fixed, \eqref{eq:dyad} in $\cX$ gives under GRH
\[
 \sum_{a\bmod q}^{*}\bigg|
       \sum_{n\equiv a\bmod q} f(n)V(n/X)
       -\frac1{\vph(q)}\sum_{(n,q)=1} f(n)V(n/X)\bigg|^2
       \ll_{a_0,b_0,V} X\sqrt{d_q\log X}.
\]
Use the weight $\sqrt v\,V(v)$ and take $t=0$.
This is a variance over classes. It makes no assertion about
an Elliott--Halberstam estimate with a maximum over the class.

\section{Mollification at any fixed power length}\label{sec:long}

In both $\V$ and $\cX$ we have the following extension of
Theorem~\ref{thm:moll}. All constants may depend on $B$.

\begin{thm}\label{thm:long}
Under the zero hypothesis of the family, for fixed $\theta>0$
and $\beta>3/4$,
\begin{equation}\label{eq:mollL}
 \E\bigg|L(s,\chi)
       \sum_{n\le T^\theta}\mu(n)\chi(n)n^{-s}
            (1-v_n/\theta)^\beta\bigg|^2
             \ll_{\theta,\beta}1,\qquad s=1/2+it .
\end{equation}
Replacing the power weight by any smooth compactly supported
function of $v_n$ gives bounded moments of every fixed positive
order.
\end{thm}

\subsect{Replacing the first factor}
For each fixed $D>0$ take $J$ smooth of compact support,
equal to one on $[0,C]$ and zero beyond $C+1$, where $C$
is sufficiently large in terms of $B,D$. Then
\begin{equation}\label{eq:replace}
 L(s,\chi)=P+O(T^{-D}),\qquad
          P=\sum_n\chi(n)n^{-s}J(v_n).
\end{equation}
For a nonprincipal character use the bound $q$ for its partial
sums and partial summation, giving $O(q(1+|t|)T^{-C/2})$.
For the principal character, present only in $\V$, subtract
the density $d_q$ in the partial sums, with the same error.
The integral of the complementary weight against $x^{-s}\dd x$
can be continued from $\Re s>1$ by integrating by parts.
The derivative falls on $J$, and a factor $1/(s-1)$ appears.
Repeated integration by parts in $\log x$ now gives
$O_j(T^{(C+1)/2}(1+|t|)^{-j})$ for each fixed $j$, which
suffices since $t\asymp T$.

For a smooth weight in the second factor take $D$ larger than
its fixed exponent of length. For an even integer moment $2r$
use $r$ copies of both polynomials in \eqref{eq:sh}. At each
prime the linear coefficient is zero, so the resulting bound
is constant. H\"older gives all smaller moments.

\subsect{The endpoint of the weight}
Extend $W(v)=(1-v/\theta)_+^\beta$ from $v\ge0$ to the left
using a smooth cutoff so that $W$ has compact support and is
smooth except at $\theta$. Then
\begin{equation}\label{eq:edge}
                    |\wh W(y)|\ll(1+|y|)^{-1-\beta}.
\end{equation}
Indeed, on a smooth dyadic piece at distance $d$ from the
endpoint we have $O_j(d^{1+\beta}(1+d|y|)^{-j})$. Sum these
bounds with $j>1+\beta$.
Take $W_0$ smooth, equal to one on $[0,\theta+1]$ and of
compact support. Put
\[
           M_y=\sum_n\mu(n)\chi(n)n^{-s} W_0(v_n)\e^{iyv_n}.
\]
It suffices to integrate $L(s,\chi) M_y$ against
$\wh W(y)\dd y/(2\pi)$. We may drop $|y|>T^{1/8}$ with
$o(1)$ error in norm. Indeed \eqref{eq:point} with $X=T$
gives $|M_y|\ll_\nu T^\nu(1+|y|)^\nu$ for every $\nu>0$,
after decreasing the parameter there in terms of $B$.
By \eqref{eq:replace} and \eqref{eq:sh} we have
$\|L(s,\chi)\|_2\ll\sqrt L$, and \eqref{eq:edge} suffices.
On the remaining range use \eqref{eq:replace} with $D$
large compared with the support of $W_0$.

\subsect{The two shifts}
For $|y|,|z|\le T^{1/8}$ we claim
\begin{equation}\label{eq:four}
  \E|P M_y\,P M_z|
      \ll \exp\bigg(\sum_{p\le T}
             \frac{|1-(\e^{iyv_p}+\e^{izv_p})/2|^2}p\bigg).
\end{equation}
Apply Theorem~\ref{thm:real} to the absolute values of
the four factors, each of order one. The resulting linear
coefficient in \eqref{eq:sh} is
$1-\e^{iyv_p}/2-\e^{izv_p}/2$. Reinstating the primes dividing
$q$ only increases the exponent. This proves \eqref{eq:four}.

Suppose $R\le |y|,|z|\le2R$, $R\ge2$.
For $v_p\le1/R$ the squared modulus is $O((Rv_p)^2)$, with
total contribution $O(1)$ by Chebyshev. For $v=v_p>1/R$ it is
\begin{equation}\label{eq:expand}
     \tfrac32-\cos(yv)-\cos(zv)+\tfrac12\cos((y-z)v).
\end{equation}
The constant term contributes at most
$\tfrac32\log\min(R,L)+O(1)$ to the exponent by Mertens'
theorem. The two single cosines each contribute
\begin{equation}\label{eq:singlecos}
                 O(1+\log\log(3+R/L)).
\end{equation}
To see this first suppose $|y|/L\le2$. Apply the prime number
theorem with error $O(x\exp(-c\sqrt{\log x}))$ by partial
summation, beginning at $\log p>L/R$. The integral of the
main term is bounded, since after the change of variable
$w=|y|\log p/L$ it is an integral of $\cos w/w$ starting
at $w\ge1$. The integrated error is bounded as well.
If $|y|/L>2$, estimate the part
$\log p\le C_4\log^2(3+R/L)$ absolutely by Mertens' theorem.
For $C_4$ large the integrated error on the remainder is
$O(1)$, since the extra factor $1+|y|/L$ from differentiating
the phase is absorbed by the exponential decay. This gives
\eqref{eq:singlecos} for $y$, and likewise for $z$.

For the last cosine we need its exponential on average.
If $R\le L$, take the frequency of $p$ to be $R v_p>1$ and
the variable to be $(y-z)/R$. In $[j,j+1)$ the prime mass
is $O(1/j)$ for $j\ge1$, by summing Chebyshev's bound over
unit intervals in $\log p$ in a band of width $L/R\ge1$.
Up to frequency $J$ the mass is at most $\log J+O(1)$
by Mertens' theorem. If $R>L$, instead take the frequency
$\log p$ and the variable $(y-z)/L$, which now ranges over
intervals of length comparable to $R/L$ for each fixed $z$.
In both cases Lemma~\ref{lem:exp} with $b=1/2$ bounds the
mean over the pair of dyadic ranges of the exponential of
the last contribution by a constant.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:long}]
Square the norm of the integral over a single dyadic range,
use \eqref{eq:edge} and \eqref{eq:four}, and apply the preceding
estimates. Taking the square root gives
\[
    \bigg\|\int_{R\le|y|\le2R}\wh W(y)P M_y\dd y\bigg\|_2
            \ll R^{-\beta}\min(R,L)^{3/4}
                       \big(\log(3+R/L)\big)^{C_5}.
\]
The bound also applies to a truncated last range.
This is summable over dyadic $R$ uniformly in $T$ for
$\beta>3/4$. For $|y|,|z|\le2$ use the bound $O(v_p^2)$
on the squared modulus in \eqref{eq:four}.
This proves \eqref{eq:mollL}. The case $q=1$ gives
Theorem~\ref{thm:moll}.
\end{proof}

\section{High moments and the endpoint of a partial sum}\label{sec:high}

A second use of the real orders in Theorem~\ref{thm:real}
is to take a high moment on one interval of norms. Write
$\log^+ y=\max(0,\log y)$ and put
\[
             a(p)=\frac{(p-2)^2}{4p},\qquad L_X=\log(2X).
\]

\begin{thm}\label{thm:high}
In $\V$ and $\cX$ under the respective zero hypotheses, fix
$p>4$ real and $A>0$. Uniformly for $2\le X\le T^A$ one has
\begin{align}
  X^{-1/2}\bigg\|\sum_n f(n)\chi(n)n^{-it}V(n/X)\bigg\|_p
      &\ll L_X^{a(p)},\qquad V\in C^\infty_c((0,\infty)),
                                      \label{eq:highsmooth}\\
  X^{-1/2}\bigg\|\sum_{n\le X} f(n)\chi(n)n^{-it}\bigg\|_p
      &\ll L_X^{a(p)}+L_X^{1/4}\log^+(X/T). \label{eq:highsharp}
\end{align}
Here $\|Y\|_p=(\E|Y|^p)^{1/p}$ and constants may depend
on $p,A,B,V$.
\end{thm}

Thus the first term suffices for the sharp sum when
$\log^+(X/T)\le L_X^{(p-1)(p-4)/(4p)}$. It also suffices
for all $X$ in the theorem if $p\ge(9+\sqrt{65})/2$.
The exponent in the $p$th moment is then $(p/2-1)^2$.
For unweighted character sums and zeta sums see Szab\'o
\cite[Theorem~3]{Szabo} and Gao \cite[Theorem~1.1]{GaoZeta}.
Dong, Wang, Zhang and Zhao \cite[Theorems~1.1 and 1.4]{DongHigh}
give bounds for weights close to a character times an imaginary
power. Their Theorem~1.7 includes $\mu$ and $\lambda$ at short
lengths and gives matching orders there for even integers $p$.
See \cite[Theorem~1.2(i)]{DongLow} for orders between two
and four with multiplicative weights.

\begin{cor}\label{cor:match}
Under the hypotheses of Theorem~\ref{thm:high}, suppose
either that $q=1$ in $\V$ or that $q$ is prime in $\cX$.
For fixed $0<\eps<1$, $p>4$ and $2\le X\le T^{1-\eps}$,
\[
   \E\bigg|\sum_{n\le X} f(n)\chi(n)n^{-it}\bigg|^p
        \asymp_{p,\eps,B} X^{p/2}L_X^{(p/2-1)^2}.
\]
\end{cor}

\begin{proof}
The upper bound follows from \eqref{eq:highsharp}. The lower
bound is due to Dong, Wang, Zhang and Zhao
\cite[Theorems~1.2(ii) and 1.4(ii)]{DongLow}. Take their
$k=p/2$, $N=\lfloor X\rfloor$ and weights $f(n)n^{-it}$
in $\cX$ and $f(n)$ in $\V$, conjugating the sum in the
latter case. Both weights have modulus one at every prime.
For $T$ sufficiently large, $N\le(T-1)/2$ and
$\log(2\min(N,T/N))\asymp_\eps L_X$.
\end{proof}

Above the size of the family we have only the upper bounds
of Theorem~\ref{thm:high}.

\subsect{Shifted input}
First take $T^\epsilon\le X\le T^A$, with $\epsilon>0$
fixed. Use $F(t)$ as in Section~\ref{sec:heights} with
$W=1$ on $[0,A+1]$ and zero beyond $A+2$.
For any fixed $m$, positive real $r_i$ and $|u_i|\le T^D$,
$D$ fixed, we have
\begin{equation}\label{eq:many}
 \E\prod_{i=1}^m|F(t+u_i)|^{r_i}
 \ll L^{\sum_i r_i^2/4}
              \prod_{i<j}g(u_i-u_j)^{r_i r_j},
    \qquad
 g(v)=|\zeta(1+1/L+iv)|^{1/2}.
\end{equation}
Indeed, use \eqref{eq:real}, restoring the primes of the
modulus in the nonnegative square before expanding it. By
the Euler product and Chebyshev's bound,
\[
   \sum_{\ell\le T,\ \ell\ {\rm prime}}
       \frac{\cos(v\log\ell)}{\ell}
       =\log|\zeta(1+1/L+iv)|+O(1)
\]
uniformly. The omitted higher powers are absolutely summable.
The change at the primes up to $T$ and the tail above $T$
each cost $O(1)$.

Here is the justification for the larger shifts in
\eqref{eq:many}. For nonprincipal characters only the
logarithm of the height in \eqref{eq:explicit} is relevant.
For the principal character in $\V$ first restrict the average
to the set where $|t+u_i|\ge T^{1/2}$ for every $i$.
The proof of Lemma~\ref{lem:block} still applies since
all additional translations are $O(T^{1/3})$. In bounding
the pole term use $|\omega|\gg T^{1/2}$ in place of
$|\omega|\asymp T$. Extend to the whole interval only on
the nonnegative polynomials in Lemma~\ref{lem:transfer},
and keep the same restricted average throughout the proof
of Theorem~\ref{thm:real}. On the excluded set use
\eqref{eq:point} for the original polynomials. The set has
relative measure $O_m(T^{-1/2})$, giving $O(T^{-1/4})$
after taking the pointwise exponent small enough. This
is absorbed in \eqref{eq:many} since the original exponential
was at least one.

\subsect{Long intervals of shifts}
Put
\[
          I_R=\frac1R\int_{-2R}^{2R}|F(t+u)|\dd u
                    \qquad (1\le R\le T^D).
\]
For an integer $m\ge5$, \eqref{eq:many} with all $r_i=1$
gives
\begin{equation}\label{eq:stars}
       \|I_R\|_m\ll L^{1/4}+L^{a(m)}R^{-1+1/m}.
\end{equation}
To verify this, take the $m$ products
$\prod_{j\ne i}g(u_i-u_j)^{m/2}$, one for each center $i$.
Their geometric mean is $\prod_{i<j}g(u_i-u_j)$.
H\"older and integration first in the $m-1$ variables
other than the center give
\[
 \frac1{R^m}\int_{[-2R,2R]^m}\prod_{i<j}g(u_i-u_j)\dd\mathbf u
   \ll_m\bigg(\frac1R\int_{-4R}^{4R}g(v)^{m/2}\dd v\bigg)^{m-1}
   \ll_m(1+L^{m/4-1}/R)^{m-1}.
\]
For $|v|\le1$ use the pole bound
$g(v)\ll\min(L,|v|^{-1})^{1/2}$.
For $S\le|v|\le2S$, $S\ge2$, truncate zeta at $S^2$
with $O(1)$ error by partial summation, including the main
integral of the tail. Raise the polynomial to an integer power
$k\ge m/8$ and apply the mean value theorem in dyadic ranges
of the product index $n$. The coefficients are bounded by
$d_k(n)/n$, where $d_k$ denotes the $k$-fold divisor function.
Up to $S$ the $L^2$ norm on the interval is $O_k(\sqrt S)$
by $\sum_n d_k(n)^2/n^2<\infty$ and a single application of
the mean value theorem. Each dyadic range above $S$ has norm
at most a fixed power of $\log(2S)$ by
$\sum_{n\le y}d_k(n)^2/n\ll_k(\log(2y))^{k^2}$, from the
Euler product. There are $O_k(\log(2S))$ ranges. Thus the
integral of $g^{m/2}$ there is $O_m(S)$ by H\"older.
This proves \eqref{eq:stars}. In particular
\begin{equation}\label{eq:far}
            \|I_R\|_p\ll_p L^{1/4} \qquad(R\ge L^C)
\end{equation}
by taking $m=\lceil p\rceil$ and $C$ large in terms of $p$.

\subsect{Nearby shifts and real orders}
For $1\le R\le L^C$ we claim, with some $\eta_p>0$,
\begin{equation}\label{eq:near}
       \|I_R\|_p\ll_{p,C} L^{a(p)}R^{-1+1/p}+L^{a(p)-\eta_p}.
\end{equation}
Take $m=\lfloor p\rfloor$, $\alpha=(p-2)/(m-2)$.
For $h(u)=|F(t+u)|$ on $I=[-2R,2R]$, use
\[
  \bigg(\int_I h\bigg)^p=p(p-1)
   \int_{\substack{s,z\in I\\s<z}} h(s)h(z)
                    \bigg(\int_s^z h\bigg)^{p-2}\dd s\dd z .
\]
This follows by integrating twice. By H\"older the inner
power is at most $(z-s)^{p-m}(\int_s^z h^\alpha)^{m-2}$.
We obtain $m$ ordered variables $u_1<\cdots<u_m$ with
$r_1=r_m=1$, all other $r_i=\alpha$, and the extra weight
$(u_m-u_1)^{p-m}$. Apply \eqref{eq:many}.

Rank the $m-1$ successive gaps from largest to smallest,
breaking ties in a fixed order. For the gap of rank $j$
and length $d$, take the index
$h_j=\lceil\log_2(1+L\min(d,1))\rceil$. Charge each pair
$i<i'$ to the largest gap between its indices and let
$b_j$ be the sum of the charges $r_i r_{i'}/2$ received at
rank $j$. For any $1\le j<m$,
\begin{equation}\label{eq:cuts}
                          \sum_{l\le j} b_l>j+p-m .
\end{equation}
Indeed the left side is the weight of the pairs across
$j+1$ nonempty groups. For $m\ge5$ it is at least
$j(2m-j-1)/4$, by concentrating as many indices as possible
in one group and using $r_i\ge1$. This suffices since
$j(2m-j-5)/4\ge1$ throughout the range.
For $m=4$, one has $1<\alpha<3/2$. For $j=1,2,3$ the
respective minima are
$\alpha+1/2$, $2\alpha+1/2$ and $(1+4\alpha+\alpha^2)/2$,
each exceeding $j+2\alpha-2$.

When the largest gap is at most one, the volume with fixed
indices is $O_m(R L^{1-m}2^{\sum h_j})$.
A pair charged to rank $j$ contributes at most
$O_p((L 2^{-h_j})^{r_i r_{i'}/2})$, by the pole bound
and boundedness away from the pole on compact sets.
The diameter costs $O_p((2^{h_1}/L)^{p-m})$ to its
indicated power. Including the normalization $R^{-p}$ gives
\[
 \ll_p R^{1-p} L^{p a(p)}
       \sum_{h_1\ge\cdots\ge h_{m-1}\ge0}
       2^{(p-m)h_1+\sum_j(1-b_j)h_j}.
\]
The exponent of $L$ is $p^2/4+1-m-(p-m)=p a(p)$.
The series converges by \eqref{eq:cuts}, on summing first
in the nonnegative differences $h_j-h_{j+1}$ with $h_m=0$.

If $j_*$ gaps exceed one, with $j_*\ge1$, their indices
are all $h_*=\lceil\log_2(1+L)\rceil$. For the corresponding
ranked lengths keep the factors $2^{h_*}/L\asymp1$ in the
volume estimate, multiplying by $O(R)$ for each such gap.
Do the same with a factor $O_p(R^{p-m})$ for the diameter
weight. Together with the first point this gives at most
$O_p(R^{1+j_*+p-m})$, absorbed by $R^p$ since $j_*\le m-1$.
For distances between one and $4R$ one may lose a fixed
power of $\log(2L)$ in
the preceding calculation, by
$|\zeta(1+1/L+iv)|\ll\log(2+|v|)$ for $|v|\ge1$.
But now $h_1=\lceil\log_2(1+L)\rceil$. The same geometric
series with this condition saves a fixed power of $L$ by
the strict inequalities in \eqref{eq:cuts}. This proves
\eqref{eq:near}.
\begin{proof}[Proof of Theorem~\ref{thm:high}]
For the smooth weight insert $W(v_n)$ and separate
$\sqrt v\,V(v)$ by Mellin inversion. Equations
\eqref{eq:near} and \eqref{eq:far}, summed on dyadic ranges
with rapidly decreasing weights, give \eqref{eq:highsmooth}.
The tail beyond a sufficiently large power of $T$ is negligible
by the polynomial bound for $F$.

For the sharp sum let
\[
                    \Delta=L^{-D_1}\min(1,T/X),
\]
where $D_1$ is a sufficiently large fixed constant.
Smooth the upper endpoint from the inside on a relative
width $\Delta$. In place of $\sqrt v\,\ind_{(0,1]}(v)$
use $\sqrt v$ times a smooth cutoff, equal to one up to
$1-\Delta$, zero from $1$ on, with derivatives of order $j$
bounded by $O_j(\Delta^{-j})$. The Mellin transform on the
imaginary axis is
\[
                 \ll_j (1+|u|)^{-1}(1+\Delta|u|)^{-j}
\]
by integration by parts. Take $D$ in \eqref{eq:many}
sufficiently large to make the tail beyond $T^D$ negligible.
Summing \eqref{eq:near} on dyadic $R\le L^C$ costs $O(L^{a(p)})$.
Beyond this point \eqref{eq:far} with the weights
$(1+\Delta R)^{-2}$ costs
$\ll L^{1/4}(\log(2L)+\log^+(X/T))$.
Here $a(p)>1/4$, so the bound in \eqref{eq:highsharp}
holds for the smoothed sum.

The discarded edge, normalized by $\sqrt X$, has squared
norm
\[
             \ll (1+X/T)(\Delta+1/X)
                 \ll L^{-D_1}+1/T+1/X.
\]
Use the mean value theorem in $\V$ and character
orthogonality after adding the principal character in $\cX$.
In the latter case each class has at most $1+X/T$ elements.
For a fixed integer $m>\max(p,9)$ the normalized edge
has $m$-norm at most a fixed power of $L$, with exponent
independent of $D_1$. Indeed the preceding argument treats
the smoothed sum. For the sharp sum alone use the transform
of $\sqrt v\,\ind_{(0,1]}(v)$, of size $O((1+|u|)^{-1})$,
through height $T^D$. Replace $X$ in this inversion by
$\lfloor X\rfloor+1/2$. The transform tail at $n$ costs
$O(T^{-D}/|\log(n/(\lfloor X\rfloor+1/2))|)$ by integration
by parts. The half-integer and the original polynomial
length give a negligible total for large $D$. There are
$O_D(L)$ dyadic ranges, so \eqref{eq:stars} suffices.
Interpolate the two edge bounds and take $D_1$ large in terms
of $p$. This proves \eqref{eq:highsharp} for $X\ge T^\epsilon$.

Finally take $\epsilon$ sufficiently small in terms of $p$
and consider $X<T^\epsilon$. Bounded $X$ is immediate.
Use $\log X$ in place of $L$, take $W$ equal to one on $[0,2]$
and zero beyond $3$, and use $X$ for frequency truncations.
Every product in the second moments needed for
Theorem~\ref{thm:real} now has length $X^{O_p(1)}\le T^{1/4}$.
Indeed for large enough $X$ the dyadic weight $V(n/X)$
requires only $v_n\le 2$, now with $v_n=\log n/\log X$.
The weights $W,K_0,J$ can have fixed supports inside
$(-1,5)$ and the number of factors at each step is bounded
in terms of $p$. Apply Lemma~\ref{lem:transfer} directly to
its square. On the torus separate the log weights by Fourier
inversion after restricting the product to primes $\le X^5$.
The squared norm of the resulting Euler product is bounded
by its exponential of the sum of squared linear coefficients
over the primes divided by the prime, up to a fixed factor,
as in \eqref{eq:mass} at zero tilt. The primes between $X$
and $X^5$ cost $O(1)$ in the exponent, and \eqref{eq:perturb}
with $T$ replaced by $X$ handles the Fourier translations.
Thus \eqref{eq:many} holds with $\log X$ in place of $L$,
without any restriction on the original heights or use of
the zero hypothesis. The auxiliary Fourier frequencies in
the proof of \eqref{eq:real} may be cut at $X^{1/4}$, since
there the absolute coefficient bounds are polynomial in $X$.
The remaining argument applies as above, truncating now at
a fixed power of $X$.
\end{proof}

\section{Low moments at long lengths}\label{sec:small}

Write $a(n)=f(n)\chi(n)n^{-it}$ in the two Dirichlet families,
and in the angular family put
\[
 a(n)=f(n)n^{-it}\sum_{\substack{\n\ {\rm primitive}\\\mathrm N\n=n}}
                                   \xi_k(\n).
\]
Thus $a(n)$ depends on the averaging parameter. Let $V$ be
of bounded variation with bounded support in $[0,\infty)$,
including the possibility $V=\ind_{[0,1]}$. For fixed $0<a<b$
define
\begin{equation}\label{eq:energy}
  D(u)=\e^{-u/2}\sum_{n\ge1}a(n)V(n\e^{-u}),\qquad
  E=\frac1L\int_{aL}^{bL}|D(u)|^2\dd u .
\end{equation}
The symbol $E$ here is unrelated to the degree bound
in Section~\ref{sec:moment}.

\begin{thm}\label{thm:energy}
Under the respective zero hypotheses,
\begin{equation}\label{eq:energy2}
     \E E\ll
     \begin{cases}
       d_q & \V,\ \cX,\\
       1   & \mg,
     \end{cases}
     \qquad
     \E E^r=o(1)\qquad(0<r<1).
\end{equation}
The estimates are uniform with $a,b,B,r,V$ fixed.
\end{thm}

\subsect{Mellin inversion in the length}
Use $W$ equal to one on $[0,b+1]$ in $F(t)$. Inserting
$W(v_n)$ in \eqref{eq:energy} has no effect for large $T$.
Apply Plancherel on the whole real axis in $u$ to the sum
with this insertion. The Mellin transform of $V$ at $1/2+iw$
is $O_V((1+|w|)^{-1})$ by integration by parts. Hence
\begin{equation}\label{eq:planch}
    E\ll_V \frac1L\int_\R |F(t+w)|^2\,\dd\omega(w),
        \qquad \dd\omega(w)=\frac{\dd w}{\pi(1+w^2)} .
\end{equation}
In $\mg$ apply \eqref{eq:ang} with the larger fixed height
bound needed for $|w|\le T^D$, and use the trivial polynomial
bound further out, taking $D$ sufficiently large. In $\cX$
the same procedure works by \eqref{eq:sh}. In $\V$ use
\eqref{eq:sh} for $|w|\le T^{1/8}$ and \eqref{eq:point}
further out. This last step avoids the possibility that
$t+w$ is small in the principal case.
These bounds prove the first part of \eqref{eq:energy2}.
For the second, we may restrict to $|w|\le K$ for a fixed
$K>1$, at a cost $O(1/K)+o(1)$ in the mean of the right side.

\subsect{A finite set of primes}
For $\mg$ take the split primes. In the two Dirichlet cases
we may pass to subsequences. If $d_q\to0$, the first
assertion suffices by concavity. Otherwise, after passing
to a further subsequence we may suppose that $d_q$ is bounded
below and membership in the set of primes dividing $q$ is
eventually constant at each fixed prime. Let $\cP$ denote
the remaining primes, that is, those eventually prime to $q$.
Then $\sum_{p\notin\cP}1/p<\infty$ in these two cases, by
the lower bound for $d_q$. In $\mg$ write $\cP$ for the
split primes. In this family pass to a subsequence
on which $p^{-it}$ tends to a limit $\eta_p$ at each split
prime, by compactness and a diagonal selection.

For $p\in\cP$ let $Z_p(w,x_p)$ be the single local factor
at height $t+w$ on the torus. Thus it is
$1-x_p p^{-1/2-iw}$ for $\mu$ and $(1+x_p p^{-1/2-iw})^{-1}$
for $\lambda$ in the Dirichlet families. In $\mg$ it is
\eqref{eq:local} at $z=\eta_p p^{-1/2-iw}$. Put
\begin{equation}\label{eq:My}
  W_p(w)=\frac{|Z_p(w,x_p)|^2}{\E_\T|Z_p(w,x_p)|^2},
     \qquad M_y=\int_\R\prod_{\substack{p\in\cP\\p\le y}}
                                W_p(w)\dd\omega(w).
\end{equation}
Each denominator is independent of $w$ by orthogonality.
All factors are strictly positive. For fixed $y$, $M_y$ is a
positive continuous function of finitely many phases, bounded
away from zero.

\begin{lem}\label{lem:joint}
Fix $H,K$ and $y$. For $B_0$ a continuous nonnegative function
of the phases at $p\in\cP$, $p\le y$, put
\[
             R_{H,K}=\frac1L\int_{-K}^K
                    |F_H(t+w)|^2\dd\omega(w),
\]
where $F_H$ is the approximant \eqref{eq:approx} of $F$
at the indicated height. Then
\begin{equation}\label{eq:conditioning}
       \limsup_{T\to\infty}\E B_0 R_{H,K}
                      \ll_{H,W,B}\E_\T B_0 M_y .
\end{equation}
The constant is independent of $y$ and $B_0$.
\end{lem}

\begin{proof}
First suppose $B_0$ is a trigonometric polynomial.
Repeat the proof of \eqref{eq:approxbd} at fixed $H$.
There are boundedly many degree vectors in \eqref{eq:budget}.
After separating $W$ by Fourier inversion, apply Cauchy's
inequality for the measure $|\wh W(v)|\dd v$ and the finite
sum over vectors. Use the absolute bound for $\exp R$,
then apply Lemma~\ref{lem:block} to the linear blocks.
The short nonnegative polynomial in the proof of
Lemma~\ref{lem:mixed} can still be transferred to the torus
with $B_0$ inserted. Each monomial of $B_0$ increases the
cost by a fixed factor, absorbed by the strict inequality
in that proof. Fourier tails before transfer remain negligible
for fixed $B_0$.

Separate $\psi$ on the torus as in the proof of
\eqref{eq:mass}. At the two Fourier frequencies $v,v'$,
the small product has height $t+w-(v+v')/L$.
Its squared norm is $O(L)$ with constant independent of
the translations, by the local orthogonality for a single
factor. Under the normalized square the phases are independent.
For $T$ sufficiently large the product of the densities
at the selected primes is, up to $o_y(1)$ uniformly,
\[
          \prod_{p\le y,\ p\in\cP} W_p\big(w-(v+v')/L\big).
\]
The selected primes contribute $O_{H,y}(1/L)$ to each
short linear majorant by \eqref{eq:short}, uniformly in
their phases. The moments at all other primes are bounded
independently of $y$ by the argument following
\eqref{eq:mass}. In particular we may first integrate over
those other primes for each choice of the selected phases.
The independent ramified sign costs a bounded factor.

Divide by $L$ and pass to the limit in both Fourier
variables and in $w$ by dominated convergence at fixed $y$,
using rapid decay and the bounded local densities. Extending
the resulting nonnegative integral in $w$ to all of $\R$
gives \eqref{eq:conditioning}. Uniform approximation from
above by nonnegative trigonometric polynomials gives the
continuous case.
\end{proof}

\subsect{A critical product}
We give the probabilistic step since the two orientations
in \eqref{eq:local} affect its normalization.

\begin{lem}\label{lem:critical}
If $0<r<1$, then $\E_\T M_y^r\to0$.
\end{lem}

\begin{proof}
Under the original product law $\mathbb P$ the variables
$M_y$ form a mean-one nonnegative martingale. Define another
law $\mathbb Q$ by choosing $w$ with distribution
$\dd\omega(w)$ and then the phases independently with
respective densities $W_p(w)$. The marginal density on
the phases through $y$ is $M_y$.
Write $B_p(z)=\log W_p(z)$, $S_y(z)=\sum_{p\in\cP,p\le y}B_p(z)$,
and condition under $\mathbb Q$ on $w$. In the Dirichlet
families we have
\[
  W_p(w)-1=-2\Re(x_p p^{-iw})/\sqrt p+O(1/p).
\]
In $\mg$ the corresponding expression is
$-4\Re(x_p)d_p(w)/\sqrt p+O(1/p)$, where
$d_p(w)=\Re(\eta_p p^{-iw})$.
Each left side has mean zero under $\mathbb P$.
Expanding $W_p\log W_p$ and $W_p(\log W_p)^2$ gives the
following conditional means and variances of $B_p(w)$,
up to $O(p^{-3/2})$ in each entry.
\[
 \begin{array}{c|cc}
     &\text{mean}&\text{variance}\\ \hline
   \V,\cX&1/p&2/p\\
   \mg&4d_p(w)^2/p&8d_p(w)^2/p .
 \end{array}
\]
Let $v_j=(j!)^4$ and $\log y_j=\exp(v_j)$.
For almost every $w$, the sums of the means and variances
up to $y_j$ are $v_j+O_w(1)$ and $2v_j+O_w(1)$, respectively.
The omitted prime set in the Dirichlet cases has finite
harmonic sum. In $\mg$ write
$2d_p(w)^2=1+\Re(\eta_p^2 p^{-2iw})$. The constant part
has the asserted contribution by Mertens' theorem modulo four.
For the oscillating part the series
$\sum_{p\in\cP}\eta_p^2p^{-1-2iw}$ converges in
$L^2(\dd\omega)$, with squared norm of the tail beyond
$y$ bounded by $O(1/\log y)$. This follows by the unit-band
estimate in Lemma~\ref{lem:exp} on each interval of length
one and summation with the Cauchy weight. The squared tail
bounds along $y_j$ are summable, so the partial sums on
that subsequence converge almost everywhere.

For almost every choice under $\mathbb Q$,
\begin{equation}\label{eq:high}
           S_{y_j}(w)\ge v_j+\tfrac12\sqrt{v_j}
                   \quad\text{for infinitely many }j .
\end{equation}
Indeed, the centered sum through $y_{j-1}$ is
$o(\sqrt{v_j})$ almost surely by Chebyshev's inequality
and $\sum v_{j-1}/v_j<\infty$. The new centered blocks
are conditionally independent and divided by $\sqrt{2v_j}$
converge in law to a standard normal by the Lindeberg theorem,
since the individual terms are bounded. They therefore exceed
$\sqrt{v_j}$ before division infinitely often, by the second
Borel--Cantelli lemma.

To pass to an integral in $z$, expand $B_p'(z)$.
Its linear term is a linear combination of $x_p,\ov{x_p}$
with coefficients $O((\log p)/\sqrt p)$ and its remainder is
$O((\log p)/p)$, uniformly in $z$. Since the conditional mean
of $x_p$ is $O(p^{-1/2})$, the mean of $S_y'(z)$ is
$O(\log y)$ and its variance is $O((\log y)^2)$ by independence
and Chebyshev's prime bound. Hence the expected total variation
on $[w,w+j^{-3}/\log y_j]$ of $S_{y_j}$ is $O(j^{-3})$.
Almost surely this variation tends to zero.
By \eqref{eq:high} and positivity of the density of $\omega$,
\[
                 M_{y_j}\gg_w j^{-3}\exp(\tfrac12\sqrt{v_j})
\]
along the indicated subsequence.

For $R>1$ let $A_y$ be the event $\max_{z\le y}M_z>R$.
We have $\mathbb Q(A_y^c)\to0$, whereas
$\mathbb P(A_y)\le1/R$ by the martingale maximal inequality.
H\"older on the two events gives
\[
             \E_\T M_y^r\le R^{r-1}+\mathbb Q(A_y^c)^r.
\]
Let $y$ and then $R$ tend to infinity.
\end{proof}
\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:energy}]
In Lemma~\ref{lem:joint} take $B_0=M_y^{r-1}$, evaluated
at the corresponding phases of the family. By H\"older,
\[
   \E R_{H,K}^r
   \le(\E B_0 R_{H,K})^r
           (\E B_0^{-r/(1-r)})^{1-r}.
\]
For fixed $y$ the latter expectation tends to $\E_\T M_y^r$
by Lemma~\ref{lem:transfer} and uniform approximation.
It follows from \eqref{eq:conditioning} that
$\limsup_{T\to\infty}\E R_{H,K}^r\ll_{H,W,B}\E_\T M_y^r$.
This tends to zero as $y\to\infty$ by Lemma~\ref{lem:critical}.

By Proposition~\ref{prop:small} the limsup of the expected
squared error in replacing $F$ by $F_H$ in the restricted
integral of \eqref{eq:planch}, with the normalization $1/L$,
is $O(\exp(-2a_0 H\log H))$. Indeed $\exp(\cU)\ll L$
for each single factor. By concavity its $r$th moment
is negligible on taking $H$ large. Let $K$ tend to infinity
to remove the tail in \eqref{eq:planch}.
The subsequence argument applied to any putative failure
of uniformity proves the assertion. Taking $q=1$ in $\V$
and $V=\ind_{[0,1]}$ proves Theorem~\ref{thm:typical}.
\end{proof}

\section{Sectors and a single horizontal line}\label{sec:angular}

An ideal in $\Z[i]$ has an angle $\alpha_\n$ modulo $\pi/2$.
For $G\in C^\infty_c(\R)$ put
\[
  g_{T,\beta}(\alpha)=\sum_{j\in\Z}G(T(\alpha-\beta-j\pi/2)),
                  \qquad \bar g_T=\frac2{\pi T}\int_\R G .
\]
The following application explains the interest in lengths
near $T^2$ in the angular family.

\begin{thm}\label{thm:sector}
Assume \eqref{eq:A}. For $0<a<b$ and $V$ as in
\eqref{eq:energy}, one has
\begin{equation}\label{eq:sector}
 \frac1L\int_{aL}^{bL}\e^{-u/2}\sup_{\beta\in\R}
  \bigg|\sum_{\n\ {\rm primitive}} f(n)V(n\e^{-u})
       \big(g_{T,\beta}(\alpha_\n)-\bar g_T\big)\bigg|\dd u=o(1).
\end{equation}
If RH also holds for $\zeta(s)$ and $L(s,\chi_{-4})$,
where $\chi_{-4}$ is the nonprincipal character modulo four,
one may omit $\bar g_T$ in \eqref{eq:sector}.
\end{thm}

\begin{proof}
The coefficient of $\exp(4ik\alpha)$ in $g_{T,\beta}$ is
\[
        \frac2{\pi T}\exp(-4ik\beta)\wh G(4k/T).
\]
Its modulus is $O_j(T^{-1}(1+|k|/T)^{-j})$ for each fixed $j$.
The mean removes $k=0$. Conjugating ideals pairs the terms
at $k$ and $-k$. For $1\le k\le CT$, $C$ fixed, use
Theorem~\ref{thm:energy} in $\mg$ at scale $CT$ with $r=1/2$
and $t=0$, enlarging the interval of exponents slightly.
Cauchy's inequality in $u$ gives $o_C(1)$ for this part,
even with the supremum inside the integral.

In dyadic blocks $S<k\le2S$ from $CT$ to $T^{b+3}$,
use the first estimate in \eqref{eq:energy2} at scale $2S$.
One fixed interval of positive exponents covers the required
range at all these scales. The contribution is
$\ll_j\sum_S (S/T)(1+S/T)^{-j}$.
The remaining tail is negligible by counting all ideals of
norm $O_V(\e^u)$ and taking $j$ large. Let $C$ tend to
infinity.

For the constant coefficient the Dirichlet series of the
primitive sum is
\begin{equation}\label{eq:zeromode}
 \sum_{\n\ {\rm primitive}} f(n)n^{-s}
         =\frac{H_f(s)}{\zeta(s)L(s,\chi_{-4})}
                          \qquad(\Re s>1),
\end{equation}
where $H_f$ has an absolutely convergent Euler product for
$\Re s>1/2$. Indeed the first coefficient on both sides
before inserting $H_f$ is $-2$ at split primes, zero at
inert primes and $-1$ at two. The remaining terms are
$O_\delta(p^{-2\Re s})$ on $\Re s\ge1/2+\delta$ after
multiplication by the zeta and Dirichlet factors.
Under the additional hypotheses the partial sums of
\eqref{eq:zeromode} up to $Y$ are $O_\eps(Y^{1/2+\eps})$.
For completeness, take the Perron cutoff at a half-integer
and height $Y^2$ on the line $1+1/\log Y$. The coefficients
are bounded by the divisor function, so the truncation error
is $O_\eps(Y^\eps)$ by summing
$\min(1,(Y^2|\log(Y/n)|)^{-1})$ with the Perron weight.
Shift to $1/2+\eps/2$ and apply \eqref{eq:Linv} with a
sufficiently small exponent on the three new sides.
Partial summation handles $V$ of bounded variation.
Thus the omitted contribution after normalization is
$O_\eps(T^{-1+b\eps})$, which suffices.
\end{proof}

\subsect{Where a fixed length would enter}
For an example take $V$ supported in $(1,1.21)$,
$G$ supported in $(0.7,1.3)$ and equal to one on $[0.85,1.05]$.
At $\beta=0$ and $u=2L$ the uncentered sum in
\eqref{eq:sector} equals, for all sufficiently large $T$,
\begin{equation}\label{eq:line}
            \sum_{m\ge1} f(m^2+1)V((m^2+1)/T^2).
\end{equation}
Indeed, choose the generator in the first quadrant.
Its length is between $T$ and $1.1T$. Its positive imaginary
part is less than $1.1\cdot1.3$, hence equals one.
Conversely every generator $m+i$ in the radial support is
primitive and its angle times $T$ is in the plateau of $G$.

For related uses of angular characters on a line see
\cite{GWX,Tangent,Offset}. The interval $|u-2L|\le 1$ has
mass at most $2/L$ in \eqref{eq:sector}. Thus a normalized
sum of size one there is consistent with the theorem.
At $X=T^2$ the fixed-length second moment in
\eqref{eq:dyadG} also falls short of a bound giving $o(T)$
in \eqref{eq:line}. The change of scale between a smooth
weight in the exponent and a smooth weight in the norm
remains significant for polynomial Chowla.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
research, writing, bibliography and internal reviews.
These are proposed proofs. No part is claimed to have been
verified and understood by a human. The supplementary file
\texttt{Mollifiers.lean} checks finite identities and inequalities
for local coefficients, exponents and cutoff parameters in
Lean 4.35.0 with Mathlib at \texttt{56a005855ea1}.
The Python script checks examples with exact arithmetic.
Neither check verifies the analytic estimates.


\begin{thebibliography}{99}
\raggedright
\interlinepenalty=10000
\setlength{\itemsep}{2.5pt}

\bibitem{Alpoge}
L.~Alp\"oge, \emph{[Announcement of work with Claude on the Riemann hypothesis and the generalized Riemann hypothesis]}, \href{https://alpo.ge/remark.pdf}{November 2026}. See also the \href{https://github.com/lsernau/grh-lean/tree/72fead102f663d5c7a407964a13dc0cf9d977207/grh-compact}{compact Lean version by lsernau and collaborators with Claude, revision \texttt{72fead102f66}}.

\bibitem{BCH}
R.~Balasubramanian, J.~B.~Conrey and D.~R.~Heath-Brown,
\emph{Asymptotic mean square of the product of the Riemann
zeta-function and a Dirichlet polynomial}, J. Reine Angew.
Math. \textbf{357} (1985), 161--181.
\doi{10.1515/crll.1985.357.161}.

\bibitem{BuiFlorea}
H.~M.~Bui and A.~Florea, \emph{Negative moments of the Riemann
zeta-function}, J. Reine Angew. Math. \textbf{806} (2024), 247--288.
\doi{10.1515/crelle-2023-0091}. See also \arp{2302.07226v1}.

\bibitem{BuiFloreaHeycock}
H.~M.~Bui, A.~Florea and A.~Heycock, \emph{Small values of
the Riemann zeta-function near the critical line}, 2026.
\arp{2610.27591v1}.

\bibitem{Chandler}
J.~Chandler, \emph{Primes of the form $p=a^2+b^2$ with $b\ll\log
p$}, 2026. \doi{10.5281/zenodo.25444946}.

\bibitem{Ch}
J.~Chinis, \emph{On the Liouville function in short intervals},
Int. Math. Res. Not. \textbf{2022}, 11203--11219.
\doi{10.1093/imrn/rnab063}. Cited version \arp{2007.06788v2}.

\bibitem{Con}
J.~B.~Conrey, \emph{More than two fifths of the zeros of
the Riemann zeta function are on the critical line},
J. Reine Angew. Math. \textbf{399} (1989), 1--26.
\doi{10.1515/crll.1989.399.1}.

\bibitem{Curran}
M.~J.~Curran, \emph{Correlations of the Riemann zeta function},
Mathematika \textbf{70} (2024), e12268.
\doi{10.1112/mtk.12268}. See also \arp{2303.10123v2}.

\bibitem{DongHigh}
Z.~Dong, W.~Wang, H.~Zhang and S.~Zhao, \emph{High moments
of character sums and zeta sums with multiplicative weights},
2026. \arp{2612.04883v1}.

\bibitem{DongLow}
Z.~Dong, W.~Wang, H.~Zhang and S.~Zhao, \emph{Moments of
orders 2 to 4 for character sums and zeta sums},
2026. \arp{2612.12677v3}.

\bibitem{Far}
D.~W.~Farmer, \emph{Long mollifiers of the Riemann zeta-function},
Mathematika \textbf{40} (1993), 71--87.
\doi{10.1112/S0025579300013723}.

\bibitem{GaoZeta}
P.~Gao, \emph{Upper bounds for moments of zeta sums},
J. Number Theory \textbf{278} (2026), 47--63.
\doi{10.1016/j.jnt.2025.04.002}. Cited version \arp{2405.12506v1}.

\bibitem{Gao}
P.~Gao, \emph{Shifted moments of angular Hecke $L$-functions},
2026. \arp{2611.29401v1}.

\bibitem{GWX}
H.~Gou, V.~Y.~Wang and M.~W.~Xu,
\emph{Landau's problems through ratios of $L$-functions},
2026. \arp{2611.18825v1}.

\bibitem{HLW}
J.~Hamdan, S.-K.~Leung and M.~D.~Wong, \emph{Low moments
of Hecke eigenvalue sums}, 2026. \arp{2609.15937v1}.

\bibitem{HarMom}
A.~J.~Harper, \emph{Sharp conditional bounds for moments
of the Riemann zeta function}, 2013. \arp{1305.4618v1}.

\bibitem{Random}
A.~J.~Harper, \emph{Moments of random multiplicative functions, I: Low moments, better than squareroot cancellation, and critical multiplicative chaos}, Forum Math. Pi \textbf{8} (2020), e1. \doi{10.1017/fmp.2019.7}.

\bibitem{Har}
A.~J.~Harper, \emph{The typical size of character and zeta sums is $o(\sqrt x)$}, 2023. \arp{2301.04390v1}.

\bibitem{HarperShort}
A.~J.~Harper, \emph{Lower bounds for low moments of character sums, I: Short sums with general multiplicative weights}, 2026. \arp{2607.01184v1}.

\bibitem{HRSFrac}
W.~Heap, M.~Radziwi\l\l{} and K.~Soundararajan,
\emph{Sharp upper bounds for fractional moments of the Riemann
zeta function}, Q. J. Math. \textbf{70} (2019), 1387--1396.
\doi{10.1093/qmathj/haz027}. Cited version \arp{1901.08423v1}.

\bibitem{HLR}
B.~Huang, J.~Liu and Z.~Rudnick, \emph{Gaussian primes in almost all
narrow sectors}, Acta Arith. \textbf{193} (2020), 183--192.
\doi{10.4064/aa190331-23-7}. Cited version \arp{1903.04005v1}.

\bibitem{IK}
H.~Iwaniec and E.~Kowalski, \emph{Analytic Number Theory},
Amer. Math. Soc. Colloq. Publ. \textbf{53}, 2004.
\doi{10.1090/coll/053}.

\bibitem{MPPTW}
K.~Matom\"aki, M.~Pandey, J.~Pliego, J.~Ter\"av\"ainen
and M.~Wang, \emph{Higher order uniformity of the primes
and cancellation of the M\"obius function in shorter intervals},
2026. \arp{2610.09567v1}.

\bibitem{MR}
K.~Matom\"aki and M.~Radziwi\l\l,
\emph{Multiplicative functions in short intervals},
Ann. of Math. (2) \textbf{183} (2016), 1015--1056.
\arp{1501.04585v4}.

\bibitem{MV}
H.~L.~Montgomery and R.~C.~Vaughan,
\emph{Multiplicative Number Theory I. Classical Theory},
Cambridge Studies in Advanced Mathematics \textbf{97},
Cambridge University Press, 2007. \doi{10.1017/CBO9780511618314}.

\bibitem{Ng}
N.~Ng, \emph{The M\"obius function in short intervals},
in \emph{Anatomy of Integers}, CRM Proc. Lecture Notes
\textbf{46} (2008). \doi{10.1090/crmp/046/19}.
See F.~Nicolae's account of Theorems~1 and 2,
\href{https://zbmath.org/1187.11025}{Zbl 1187.11025}.

\bibitem{OAI386}
OpenAI, \emph{The Riemann hypothesis for elliptic curves over
$\mathbb Q$ and their symmetric powers}, \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/The-Riemann-hypothesis-for-elliptic-curves-over-Q-and-their-symmetric-powers-December-19-2026/paper.pdf}{preprint
of 19 December 2026}, OpenAI Math, revision \texttt{25d68c071b48}.
See also the \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/docs/386.md}{guide
to the Lean formalization}.

\bibitem{Tangent}
B.~Pouly, \emph{Recovering a horizontal line with angular
characters}, 2026. \doi{10.5281/zenodo.25467980}.

\bibitem{Offset}
B.~Pouly, \emph{Liouville and M\"obius on a fixed Gaussian
line from ratios of Hecke $L$-functions}, 2026.
\doi{10.5281/zenodo.25474641}.

\bibitem{Rad}
M.~Radziwi\l\l, \emph{Limitations to mollifying $\zeta(s)$},
2012. \arp{1207.6583v3}.

\bibitem{RSTwists}
M.~Radziwi\l\l{} and K.~Soundararajan, \emph{Moments and
distribution of central $L$-values of quadratic twists of
elliptic curves}, Invent. Math. \textbf{202} (2015), 1029--1068.
\doi{10.1007/s00222-015-0582-z}. See also \arp{1403.7067v1}.

\bibitem{SunNegative}
Y.~Sun, \emph{Critical $k=1/2$ negative moments and endpoint
large deviations of $\zeta(s)$ down to the zero-spacing scale
under the Riemann hypothesis}, 2026.
\href{https://hexagonmath.org/2612.01608v1}{Hexagon 2612.01608v1}.

\bibitem{Szabo}
B.~Szab\'o, \emph{High moments of theta functions and
character sums}, Mathematika \textbf{70} (2024), e12242.
\doi{10.1112/mtk.12242}. Cited version \arp{2303.14561v1}.

\end{thebibliography}
\end{document}